\documentclass[12pt,oneside,openany,notitlepage]{report}
\usepackage[paperwidth=6.3in,paperheight=9.3in,margin=.84in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{microtype,xcolor}
\definecolor{teal}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Infinitely many companions of a smooth projective sixfold},
 pdfauthor={David Ganz (contributor), AI-generated manuscript}]{hyperref}

\makeatletter
\renewcommand{\@makechapterhead}[1]{%
  \noindent{\color{teal}\bfseries\small \MakeUppercase{\@chapapp} \thechapter\par}
  \vspace{.45em}
  {\raggedright\color{teal}\LARGE\bfseries #1\par}
  \vspace{1em}}
\renewcommand{\@makeschapterhead}[1]{%
  {\raggedright\color{teal}\LARGE\bfseries #1\par}
  \vspace{1em}}
\makeatother

\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{chapter}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{\mathbf G}
\newcommand{\PP}{\mathbf P}
\newcommand{\cS}{\mathcal S}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\ba}{\overline}
\newcommand{\sign}{\{\pm1\}}
\newcommand{\Vfour}{\mathcal V}

\title{\bfseries\color{teal} Infinitely many companions\\of a smooth projective sixfold}
\author{David Ganz \small (contributor)}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}\small
We construct a smooth projective variety over $\Q$ having infinitely
many pairwise nonisomorphic rational forms isomorphic to it over every
completion. This gives a negative answer to Conjecture~1 in
\S5 of Mazur's \emph{On the passage from local to global in number
theory}. The examples have a common embedding degree, a common dense
open, a rational point and a common biquadratic splitting field.
We blow up a product of three K3 surfaces in a point and a surface.
On an exceptional conic of the K3 surface two automorphisms act by
$t\mapsto-t$ and $t\mapsto2t$. Three quadratic twists always leave
one factor available for local rescaling. Globally the fixed planes
of the involutions in the divisor lattice obstruct rescaling. This
proof is independent of the geometric Picard number. We also describe
the full set of companions of an explicit example through local
multiplier groups and determine all their rational automorphisms.
For a second equation a finite-field calculation gives geometric
Picard number four. In that example the full companion set is
indexed by the integers and the geometric automorphism group is
finitely presented.
\end{abstract}

\begin{center}
\footnotesize AI-generated research manuscript for independent review.\\
No claim of priority or formal verification.
\end{center}
\tableofcontents

\chapter{The local and global questions}
For a number field $k$ and a smooth projective geometrically integral
$k$-variety $X$, put
\[
 \cS_k(X)=\{[Y]_k:Y_{k_v}\simeq X_{k_v}\text{ for every place }v\}.
\]
Isomorphisms in this definition preserve no auxiliary data. An element
of this set is called a companion. All varieties in the set are
geometric forms of $X$, as we recall in Chapter~\ref{sec:forms}.
Mazur asks whether $\cS_{\Q}(X)$ must be finite and, separately,
whether the subset admitting projective embeddings of bounded
degree must be finite \cite[\S5, pp.~10--11 of the preprint]{Mazur}.

\begin{theorem}\label{main}
Over each number field $k$ there is a smooth projective family
$X\to\G_{m,k}$ with geometrically integral six-dimensional fibres
such that
\[
 \Z\longrightarrow\cS_k(X_1),\qquad n\longmapsto[X_{2^n}]_k
\]
is injective. The injection remains an injection into the companion
set after each finite extension of odd degree. All these varieties
\begin{enumerate}[label=(\roman*)]
\item become isomorphic over one biquadratic extension,
\item contain an isomorphic dense open over $k$ and have $k$-points,
\item are simply connected of Kodaira dimension zero over $\C$,
\item admit embeddings in a common projective space over $k$ with a
common Hilbert polynomial.
\end{enumerate}
Over $\Q$ the auxiliary surface can be taken to be
\eqref{explicit}, with twisting square classes $13,17,221$.
\end{theorem}

In particular even prescribing the entire Hilbert polynomial of
\emph{some} embedding does not give the finiteness in Mazur's second
question. The local isomorphisms need only identify the underlying
varieties. Their behaviour on polarizations is discussed in
Chapter~\ref{sec:local}.

\section{How the example works}
Start with the resolution $S$ of a nodal triquadric in $(\PP^1)^3$.
The node gives a curve $D\simeq\PP^1$ on $S$. Two automorphisms $j,h$
of $S$ act on $D$ as sign change and doubling. They commute on $D$.
On $S$, commuting even at the level of divisor classes with $j$ is
a strong restriction for an automorphism preserving $D$. Its action
on $D$ then has finite order. Thus $h$ and $j$ cannot commute on $S$.

In $S^3$ we retain the point $(0,0,0)$ and the closed surface with
torus equation $t_1t_2t_3=a$ in $D^3$. Blowup makes both centres
recoverable from the abstract variety. The three copies of $S$ are
twisted by $j$ through the three nonzero characters of a four-group.
Every decomposition group is cyclic. It leaves at least one copy
untwisted, where $h$ moves $a$ to $2a$. Over the ground field every
copy is constrained by $j$. Recovering all isomorphisms and applying
this constraint are separate steps of the proof.

For the explicit example we will also prove the following.
\begin{theorem}\label{normal}
For \eqref{explicit} over $\Q$ there is a subgroup
$H\subset\Q^\times$ containing $-1$ and $2$ such that
\[
 H/\sign\xrightarrow{\ \sim\ }\cS_\Q(X_1),
 \qquad a\longmapsto[X_a]_\Q .
\]
The group $H$ is given by local tests on the automorphisms of
$(S,D,0,\infty)$ in \eqref{groupH}. Every companion has exactly four
rational automorphisms and has a rational point. A single finite
extension splits all of them.
\end{theorem}

In the proof of Theorem~\ref{normal} an arbitrary companion initially
has a descent datum involving permutations and arbitrary geometric
automorphisms. Restriction to the field of definition of the geometric
divisor lattice reduces this to three involutions. Determinants on
second cohomology then recover the characters over the original field.

\section{Background}
Mazur's discussion includes positive results for finite geometric
automorphism groups and varieties of general type \cite{Mazur}.
The fact that K3 automorphism groups need not be commensurable with
arithmetic groups is discussed by Totaro \cite{Totaro}. For an
irreducible symplectic variety in characteristic zero Takamatsu
proves finiteness of twists split by a fixed finite extension
\cite{Takamatsu}. Our sixfold is a blowup of a product and the
space of two-forms already has dimension three. The use of double
projections is related to the automorphisms of Wehler varieties
\cite{CO}. Infinite sets of real forms are known from the work of
Lesieutre and of Dinh and Oguiso \cite{Les,DinhOg}. Here all the
examples must agree over the real field and also at every finite
place.

This article develops the MathProofs drafts on companions
\cite{MP,MPsix}. The earlier construction uses paired factors and a
projective bundle to impose a restriction on divisor classes. A single
exceptional curve and a Galois action on those classes suffice here.
No group-theoretic undecidability construction or assumption on
Tate--Shafarevich groups enters the proof. We use standard K3
surface facts as in \cite{Huy} and ordinary finite Galois descent
\cite{Stacks}. By a geometric statement we mean one over an
algebraically closed field of characteristic zero, except in the
specified reduction arguments.

\section{Two models and the results that distinguish them}
The explicit equations serve different purposes. Both resolve
to K3 surfaces with the same parametrized exceptional curve and
the same three deck actions. Equation~\eqref{explicit} provides
a direct geometric proof at the primes used for descent. In
this example we recover every companion from a scale, without
assuming a rank computation or a description of every geometric
surface automorphism. Determining the entire subgroup $H$ for
that equation remains open in this work.

For \eqref{four} the geometry over $\F_3$ is arranged to give
a certificate for the geometric Picard number. This yields
a more precise result, Theorem~\ref{exact}. Each companion has
exactly one integer index. Over an arbitrary characteristic-zero
field two distinct indices become equal if and only if at least
one of $13,17,221$ is a square. For this second family we write
$X_a^\star$ to distinguish it from the original example. The
geometric automorphism group is finitely presented, yet has no
classifying space with finite three-skeleton. Every quadratic
twist of the auxiliary surface by the indicated involution has
dense rational points, and the same holds on every sixfold
companion over the ground field.

Several features of the problem are best seen through the
consequences of the classification.
\begin{itemize}
\item Field extension can erase the entire integer obstruction,
or it can create infinitely many companions of a reference that
previously had just one. The change is controlled exactly by the
global and local ranks of the three characters.
\item Finite quotients of the geometric automorphism group
recover the index modulo every positive integer. At the same
time all comparisons are possible over the rings of integers
of the completions away from a single finite set.
\item The cost of an isomorphism, measured by a mixed intersection
on the untwisted product, grows quadratically with the distance
between the indices. After descent, a related lower bound holds
for degrees of graphs in any fixed relative embedding.
\item For a product of sixfolds one must also track how a multiset
of characters is partitioned into triples.
Theorem~\ref{partitions} gives a classification and an example
in which replacing each factor by one of its companions misses
further companions of the product.
\end{itemize}

\section{Guide to the proofs}
For the finiteness questions alone, Chapters~\ref{sec:K3}
through \ref{sec:local} give the proof with an existential
choice of primes and surface. Chapter~5 fixes every coefficient
for the rational case. Chapter~\ref{sec:forms} treats arbitrary
forms by a local conjugacy argument. The route to the exact
sixfold classification uses the separate calculation of
Chapter~\ref{sec:four}, detailed in Appendix~\ref{sec:code}.
The finite presentation and further arithmetic results through
Chapter~\ref{sec:density} concern that second model.

Chapter~\ref{sec:invariants} describes why the changing centres
give identical Chow rings and additive invariants. Chapters
\ref{sec:bundle} and \ref{sec:vertical} provide a higher-dimensional
route to exact classification, replacing the rank calculation
by a recoverable projective bundle. Chapter~\ref{sec:products}
returns to the rank-four model. Chapter~\ref{sec:subgroup}
isolates an abstract group comparison and its limitations for
geometry. Chapter~\ref{sec:abelian} treats abelian factors,
including an application conditional on a separate construction
of abelian varieties. None of the preceding proofs uses that
conditional application.

\chapter{A nodal triquadric and its exceptional curve}\label{sec:K3}

Use affine coordinates $x,y,z$ on $(\PP^1)^3$ and homogenize
separately to degree two in each variable. Write
\[
 q=x^2+(y+2z)(y+z).
\]
We need a hypersurface $T$ with this quadratic term at $O=(0,0,0)$,
no terms of lower degree, no other singularities, and all three
double projections finite. Here a double projection forgets one
coordinate. We first show existence without specifying coefficients.

\begin{lemma}\label{exist}
The equations $q+R=0$, with $R$ an arbitrary linear combination
of monomials of individual degrees at most two and total degree
at least three, satisfy these requirements on a nonempty Zariski
open of the coefficient space.
\end{lemma}
\begin{proof}
The varying monomials vanish simultaneously exactly on the three
axes through $O$. Indeed, away from these axes use exponent two on
each nonzero coordinate, including any infinite coordinate, and zero
on the others. On an axis the fixed equation restricts to a nonzero
multiple of a pure square. The linear system spanned by $q$ and the
varying terms thus has only $O$ as a base point. Bertini in
characteristic zero, followed by restriction to the chart where the
coefficient of $q$ is one, gives the assertion on singularities.
At $O$ the tangent conic is smooth, so the singularity is an
ordinary double point.

For instance a fibre in the $x$-direction with $y,z$ both nonzero
is contained in the hypersurface only under three independent
linear conditions. Use the coefficients of $x^i y^2z^2$,
$0\le i\le2$, which work even at infinity. Such fibres have only
two parameters. If a fixed coordinate is zero, the fibre either
is an axis or meets one away from $O$, ruling out containment.
The same proof works in the other directions. The bad incidence
projects to a closed set by properness of the base of each pencil.
With whole fibres excluded, the projections are proper and
quasi-finite, hence finite of degree two.
\end{proof}

In particular rational choices exist. The following arguments work
for every such choice over $\Q$. Let $S\to T$ be the blowup at $O$,
with exceptional curve $D$. The exact sequence of the hypersurface
and the cohomology of $\mathcal O(-2,-2,-2)$ show geometrically that
$H^0(T,\mathcal O_T)$ consists of constants and $H^1(T,\mathcal O_T)=0$.
The surface is a hypersurface regular in codimension one, hence normal,
and connectedness now gives integrality. The blowup resolves the
ordinary node, with $D$ the plane conic of equation $q=0$ and normal
bundle $\mathcal O_{\PP^2}(-1)|_D$ of degree $-2$. Adjunction gives
$K_T=0$. In the ambient blowup the discrepancy two cancels the
multiplicity two of the surface, giving $K_S=0$. The node is a
rational double point, so the irregularity remains zero. Thus $S$ is
a K3 surface.

Denote the three pulled-back coordinate pencils on $S$ by
$H_1,H_2,H_3$. Intersection in the ambient product and contraction
of $D$ give
\begin{equation}\label{gram}
 H_i^2=0,\quad H_iH_l=2\ (i\ne l),\qquad H_iD=0,\qquad D^2=-2.
\end{equation}
In particular the four classes are independent. Each pencil is
complete. Indeed apply the hypersurface sequence tensored by the
ambient coordinate line bundle and use that
$\mathcal O(-1,-2,-2)$ and its permutations have zero cohomology,
then use normality to pull sections to $S$. Each $H_i$ is primitive
in $\Pic(S)$ geometrically. If $H_i=mU$, $m\ge2$, then $U^2=0$
and $U$ has positive degree for any ample divisor. Riemann--Roch
and Serre duality give at least two independent sections of $U$.
Their degree $m$ monomials are independent by nonconstancy of
their ratio. This contradicts $h^0(H_i)=2$.

\section{The three involutions}
Over the base of each finite double projection, $T$ is its
normalization in a quadratic extension. Field conjugation therefore
acts regularly on $T$. It fixes $O$, the unique singularity, and
lifts to $S$. Write $\tau_i$ for these involutions, in coordinate
order. All are defined over $\Q$. The linear term of a root
exchange at $O$ is that for $q$ alone. Indeed for the variable $u$
with polynomial $A u^2+B u+C$ the exchange is
$u\mapsto -u-B/A$, and $A$ is a unit at the origin with $B$ there
zero. On the exceptional plane we obtain the projectivized
reflections with normals the coordinate vectors for $q$.

Here is a parametrization keeping track of all three actions
simultaneously. Identify the tangent vector $(x,y,z)$ with
\[
 M=\begin{pmatrix}-x&y+2z\\ y+z&x\end{pmatrix}.
\]
Then $q=-\det M$ and $D$ parametrizes nonzero nilpotent matrices
up to scalar. Send $M$ to its kernel line, with coordinate $t$ for
the line generated by $(t,1)^{\mathsf t}$. This is an isomorphism
since the image of each such nilpotent equals its kernel, and
$\operatorname{Hom}(\Q^2/\ell,\ell)$ is one-dimensional for a
given line $\ell$, compatibly in families. Conjugation by each of
the three coefficient matrices fixes its span and negates its
orthogonal complement for $q$ by the trace-zero matrix identity
$UV+VU=\operatorname{tr}(UV)I$. Projectively this is the desired
reflection. On kernel lines the three maps are consequently
\[
 -t,\qquad 1/t,\qquad 2/t .
\]
We will use
\begin{equation}\label{jh}
 j=\tau_1,\qquad h=\tau_3\tau_2,\qquad
 j|_D(t)=-t,\quad h|_D(t)=2t.
\end{equation}

\section{A fixed plane independent of Picard number}
Put $L=\NS(S_{\ba\Q})\otimes\Q$. We identify the geometric
Picard and N\'eron--Severi groups, since the Picard variety is
trivial. This lattice is torsion-free, for instance by the
exponential sequence and simple connectivity over $\C$.

\begin{lemma}\label{plane}
For every $i$, with $\{i,l,m\}=\{1,2,3\}$, one has
\begin{align}
 L^{\tau_i^*}\cap D^\perp&=\Q H_l+\Q H_m,\label{fixedplane}\\
 \tau_i^*H_i&=-H_i+2H_l+2H_m .\label{reflection}
\end{align}
The group of geometric automorphisms preserving $D$ and commuting
with $j^*$ on $L$ is finite. Also $j^*$ is nonidentity on $L$.
\end{lemma}
\begin{proof}
Write $\pi:S\to(\PP^1)^2$ for projection omitting $i$ after
resolution. Off the point below $D$ the identity
\[
 \pi^*\pi_*A=A+\tau_i^*A
\]
holds on divisors by the finite double cover formula. For a split
prime divisor the two summands are distinct. For an inert prime
the pushforward has factor two, and for a ramified prime the
pullback has factor two. These are all possibilities in
codimension one. The error on $S$ is supported on $D$. For
$A\cdot D=0$ both sides have zero intersection with $D$, so the
error vanishes by $D^2=-2$. On invariant classes this expresses
$2[A]$ as a pullback. The two rulings supply the reverse inclusion.
Taking $A=H_i$, the pushforward has bidegree $(2,2)$ by the
projection formula and \eqref{gram}. This proves
\eqref{reflection} and nontriviality.

An automorphism as in the lemma preserves the plane
\eqref{fixedplane} for $i=1$. Its isotropic lines are the two
ruling lines. Nefness selects their positive rays and primitivity
selects the vectors $H_2,H_3$. Thus their sum and $D$ are fixed.
For large $r$ the class
\begin{equation}\label{ample}
 r(H_2+H_3)-D
\end{equation}
is ample. Indeed the class before exceptional correction comes
from a high power of an ample class on $T$ by finiteness of its
double projection, and $-D$ is relatively ample on the blowup.
The group therefore preserves an ample line bundle. After taking
a very ample power, its full stabilizer is a closed algebraic
subgroup of a projective linear group. It has zero tangent space
since contraction with a nowhere vanishing two-form identifies
vector fields with one-forms and $H^0(S,\Omega^1)=0$. The
stabilizer is finite.
\end{proof}

\begin{remark}
The same fixed-plane argument describes the action on any
extra divisor classes. Inside $L$ take
\[
 N_0=\langle H_1,H_2,H_3,D\rangle^\perp.
\]
By \eqref{reflection} this space is preserved by all three
involutions. Its intersection with the invariant plane in
\eqref{fixedplane} is zero by \eqref{gram}. Each involution
therefore acts on $N_0$ as minus the identity. Every even
deck word fixes $N_0$ pointwise. In particular $h$ fixes this
whole space even though its action on the coordinate lattice
has infinite order. The latter follows already from
\eqref{reflection} by alternately reflecting entries two and
three of the initial vector $(1,1,1)$.
\end{remark}

\chapter{Two centres determine every isomorphism}\label{sec:recovery}

In $Z=S^3$ use the point $o=(0,0,0)\in D^3$ in the $t$-coordinates.
For $a\ne0$ take also the closed surface
\[
 B_a=\{u_1u_2u_3=a v_1v_2v_3\}\subset D^3,\qquad
 t_i=u_i/v_i .
\]
The point is off $B_a$. On the torus the surface is a copy of
$\G_m^2$. Any boundary point has both a zero coordinate and
an infinite coordinate, so the boundary has dimension at most
one. At such a point either the zero or the infinity is unique,
giving a nonvanishing partial derivative in a corresponding
coordinate chart. This proves smoothness, also relatively over
the parameter torus. The hypersurface is pure of dimension two
and its torus is dense, so it is geometrically integral. Every
one-factor projection of $B_a$ has image $D$.

Let $W_a=\Bl_{\{o\}\,\amalg\, B_a} Z$. These blowups form a smooth
projective family with geometrically integral fibres over $\G_m$.
Indeed the two smooth disjoint centres are relatively regular
embeddings of codimensions six and four. Locally in the \'etale
topology their defining ideals have relative coordinates as
generators. The resulting affine blowup charts are smooth and
commute with base change. The family is projective by the
projectivity of the blowup and that of the product.

\begin{lemma}\label{product}
Every geometric birational self-map of $Z$ is a product of
automorphisms of $S$ followed by a permutation.
\end{lemma}
\begin{proof}
Let $\omega_i$ be the pullbacks of a volume form of $S$. They form
a basis of $H^0(Z,\Omega^2)$ by the product formula and vanishing
of one-forms on $S$. A birational map to a proper target is defined
at codimension-one points of the smooth source by the valuative
criterion. Pullback of regular forms thus extends across the
remaining locus by local freeness and normality. Applying the
same argument to the inverse gives an invertible action on global
forms compatible with wedge products. Since the three
$\omega_i\wedge\omega_l$ for $i<l$ are independent by their
multidegrees, the only lines with exterior square zero are
$\langle\omega_i\rangle$.

After a permutation each line is preserved. On the open set where
the map is an isomorphism, the kernel of $\omega_i$ is the tangent
space along the projection forgetting all factors except $i$.
Thus the component mapping to factor $i$ has zero differential on
the other factors. Equivalently the induced functions from that
target are killed by the differential over the function field of
the $i$-th source factor. In a finitely generated field extension
of characteristic zero this kernel consists of elements algebraic
over the base field, by extension of transcendence bases. Here the
base field is algebraically closed in the total field because the
generic fibre is geometrically integral. The component therefore
factors rationally through factor $i$. The inverse gives inverse
factor maps. Birational maps of smooth minimal K3 surfaces are
regular isomorphisms by uniqueness of minimal models for
nonruled surfaces.
\end{proof}

Define the geometric groups
\[
 A=\Aut(S,D,0,\infty),\qquad P=A^3\rtimes\mathfrak S_3
\]
with both points fixed individually. The restrictions to $D$ are
scalings $t\mapsto\lambda(f)t$. For $p\in P$ write $f_i$ for the
map from position $i$ to position $\sigma(i)$, and put
$\mu(p)=\prod_i\lambda(f_i)$. This gives a homomorphism since
permutations preserve the product. All the data defining $A$
are rational. In particular $\mu$ is Galois equivariant.

\begin{proposition}\label{isos}
For geometric parameters $a,a'$ there is a natural bijection
\begin{equation}\label{scale}
 \operatorname{Isom}(W_a,W_{a'})
   \ \longleftrightarrow\ \{p\in P:\mu(p)=a'/a\},
\end{equation}
compatible with composition and field conjugation. In particular
$\Aut(W_1)=\ker\mu$.
\end{proposition}
\begin{proof}
An isomorphism induces a birational self-map on the product by
blowing down. By Lemma~\ref{product} it extends uniquely to a
product automorphism up to permutation. Commutation with the
blowdowns holds everywhere by separatedness. The locus below
positive-dimensional fibres is exactly the disjoint union of the
two centres, which are distinguishable by dimension. Each factor
map therefore preserves $D$ by projection of $B_a$ and fixes zero
by the point centre.

Put $F_i=f_i|_D$. Matching the surface centres implies the identity
of rational functions
\[
 F_1(x)F_2(y)F_3(a/(xy))=a'.
\]
If $F_1$ had a pole at a finite nonzero $x$, then over the
function field in $y$ this pole could not cancel, since the only
zero of $F_3$ is zero. By symmetry each pole must be infinity.
Thus all factor maps belong to $A$ and \eqref{scale} follows.
Conversely these product maps match the two centres as closed
subschemes, hence lift by functoriality of blowups. The lifts are
unique by agreement on a dense open. These constructions give
both asserted compatibilities.
\end{proof}

The point centre removes a genuine ambiguity. Simultaneous
inversion in all three coordinates takes $B_a$ to $B_{a^{-1}}$
and is realized by $\tau_2$ on each factor. It moves $o$.
The arguments above also apply over algebraically closed
extensions of $\ba\Q$. In fact the group $A$ is unchanged as a
group of geometric points. The automorphism scheme of a projective
variety is locally of finite type by its graph realization in the
Hilbert scheme. For $S$ all tangent spaces vanish as in
Lemma~\ref{plane}. Each finite type chart thus consists of
isolated reduced points over $\ba\Q$ and acquires no new points
after such extension. Preservation of the indicated subvarieties
is unchanged by faithfully flat extension.

\chapter{Three quadratic twists}\label{sec:local}

For a field $k$ write $\Gamma_k$ for its absolute Galois group.
Characters here take values in $\F_2$. A square class
$d\in k^\times/k^{\times 2}$ in multiplicative notation gives
$\chi_d$ by the action on a square root, with a square giving
the zero character. Choose $p,r\in\Q^\times$ and write
\[
 (\chi_1,\chi_2,\chi_3)=(\chi_p,\chi_r,\chi_{pr}),\quad
 F=\Q(\sqrt p,\sqrt r).
\]
Their sum is zero. The subgroup
$\Vfour=\{(\epsilon_i)\in\F_2^3:\sum_i\epsilon_i=0\}$ acts on the
product by $j^{\epsilon_i}$ on factor $i$. These actions fix $o$
and preserve $B_a$ since their signs multiply to one. The
homomorphism
\begin{equation}\label{J}
 J_\chi(\gamma)=(j^{\chi_1(\gamma)},j^{\chi_2(\gamma)},
                       j^{\chi_3(\gamma)})
\end{equation}
therefore defines descent on the entire family $W_a$, acting
together with ordinary field conjugation. Write $X_a$ for the
result, also after base change. Equivalently take the product of
the three individually twisted K3 surfaces and blow up the two
descended centres. This descent is effective for projective
schemes over the finite Galois cover \cite{Stacks}. A relatively
ample bundle descends after tensoring its translates with their
natural permutation linearization. Smoothness and geometric
integrality of fibres follow after splitting.

\begin{lemma}\label{chars}
For a finite Galois extension $E/\Q$ there are positive primes
$p,r$ such that $F$ is biquadratic, linearly disjoint from $E$,
and at every place of $\Q$ at least one of $p,r,pr$ is a square.
\end{lemma}
\begin{proof}
By Dirichlet choose distinct unramified primes for $E$ with
$p\equiv1\bmod8$ and $r\equiv1\bmod 8p$. The three quadratic
subfields ramify at $p$ or $r$, proving disjointness. At each odd
prime away from these, nonsquare units have square product by
the residue field test and Hensel's lemma. At $p$ the class of
$r$ is trivial and at $r$ use quadratic reciprocity. At two both
are squares and at infinity both are positive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} apart from the specified equation]
Take $E$ containing the normal closure of $k$ and splitting the
Galois action on $L$. It exists by taking defining fields for
divisors representing a lattice basis and passing to a normal
closure. Use Lemma~\ref{chars}. For any extension field in which
some $\chi_i$ vanishes, the action $h^{m-n}$ in that factor alone
gives an equivariant map $W_{2^n}\to W_{2^m}$ by \eqref{jh} and
Proposition~\ref{isos}. It descends since every twist in that
factor is trivial. This applies at every completion of $k$, at
every completion after extension, and over $kF$.

Let $k'/k$ be finite of odd degree. Then $[Ek':E]$ is odd, since
$E/k$ is Galois and this degree equals $[k':E\cap k']$.
Consequently $\Gamma_{Ek'}$ still has full image in
$\Gal(F/\Q)$, as $EF/E$ has degree four and $Ek'/E$ has odd
degree. An isomorphism over $k'$ after untwisting recovers a
product map by Proposition~\ref{isos}. The descent equation is
\begin{equation}\label{desc}
 f_i j^{\chi_i(\gamma)}
  =j^{\chi_{\sigma(i)}(\gamma)}\,{}^\gamma f_i
 \qquad(\gamma\in\Gamma_{k'}).
\end{equation}
For $\gamma\in\Gamma_{Ek'}$, the action on $L$ is trivial.
Thus $({}^\gamma f_i)^*=f_i^*$ on $L$, without having to know
a defining field for $f_i$ itself. Taking pullbacks gives
\[
 (j^*)^{\chi_i(\gamma)} f_i^*
    =f_i^*(j^*)^{\chi_{\sigma(i)}(\gamma)} .
\]
Since $j^*\ne1$ the two characters must agree on this subgroup.
All three there are distinct and nontrivial. It follows that
$\sigma=\id$ and that each $f_i^*$ commutes with $j^*$.
Lemma~\ref{plane} makes every $\lambda(f_i)$ a root of unity.
Their product $2^{m-n}$ then forces $m=n$.

Removing $D^3$ from the product before twisting gives a common
dense open. The point $(\infty,\infty,\infty)$ is fixed by the
signs and lies off both centres. Over $\C$, products of K3
surfaces are simply connected. Blowup here preserves simple
connectivity. Indeed the complement of the centres has the same
fundamental group as the product by transversality in real
codimension at least four, and every loop upstairs can be moved
off the exceptional divisors. The plurigenera are unchanged by
smooth blowup, also directly by pullback and extension across
codimension two downstairs, giving Kodaira dimension zero.

Finally a single relatively very ample bundle on the projective
family gives an embedding into a fixed projective space over
the affine base, using finitely many generators. The Hilbert
polynomial of the fibres is locally constant by flatness, hence
constant on $\G_m$. This proves all assertions except the
explicit choice proved below.
\end{proof}

\begin{corollary}\label{degrees}
For two distinct indices the finite extension degrees over $k$
for which an isomorphism exists over some extension of that degree
are exactly the positive even integers.
\end{corollary}
\begin{proof}
Odd degrees have just been excluded. Over a quadratic subextension
of $kF/k$ one character vanishes. Adjoin over that subfield a
root of an Eisenstein polynomial of any prescribed degree.
\end{proof}

\section{Integral comparisons and polarizations}
The local agreement can be made integral outside a single finite
set. Spread out the family, the product, the centres, the
automorphisms $j,h$ and their inverses over $\mathcal O_k[1/N]$,
inverting also $2$ and primes of ramification of $kF/k$. All
identities needed for the two generators hold after this one
localization by finite presentation. In particular $h$ on one
factor carries the centre at $a$ to the centre at $2a$, as an
identity of families. The same assertion for all powers follows
by composition. Each $2^n$ is a unit on this base. At a remaining
finite place the splitting cover is finite \'etale with cyclic
decomposition group. On one component a trivial character gives
the same equivariant isomorphism as before, which descends over
$\mathcal O_{k_v}$. This supplies compatible comparisons at all
powers of each such prime.

For a fixed companion $X_a$ the geometric automorphism group is
discrete. Indeed $W_a$ has no vector fields, by restriction and
extension to $S^3$ off the two centres. An ample polarization
therefore has finite geometric stabilizer. If the chosen rational
embeddings were required to be matched as polarized varieties
over every completion, the resulting companion set for that
polarized reference would be finite. To see this directly, take
a finite Galois extension defining all elements of the stabilizer.
On its absolute Galois group any locally trivial descent cocycle
becomes a homomorphism trivial on decomposition groups, hence
trivial by Chebotarev. Only finitely many cocycles on the
remaining finite quotient are possible. If the polarization is
specified by a line bundle class, equality of the geometric
classes for two rational bundles implies equality over $k$ by
descent or by base change of sections of their quotient. Thus
the bounded degree phenomenon here requires the unpolarized
isomorphism relation.

\chapter{An equation with prescribed unramified primes}

For Theorem~\ref{main} over $\Q$ use $b=221$ and the second model
in \cite{MPsix}, with the same homogenization convention as before.
\begin{equation}\label{explicit}
 \begin{aligned}
 0={}&q+b(x^2y+y^2z+z^2x+xyz/11)\\
     &+x^2y^2+y^2z^2+z^2x^2+223x^2y^2z^2 .
 \end{aligned}
\end{equation}
We verify finiteness by a test at 11. Smoothness after resolution
and the required unramifiedness both follow from calculations at
13 and 17. We use no assertion about good reduction at 11.

\section{Whole fibres}
Let $(X,Y,Z)$ range over the cyclic permutations of $(x,y,z)$.
If a whole $X$-line lay on the surface, the coefficients of
$1,X,X^2$ would vanish at one point of the projective $Y,Z$ base.
Take a number field of definition and specialize at a place over
11. The two end coefficients are integral, and since
$b\equiv1$, $223\equiv3$ modulo 11 their reductions are
\begin{align*}
 L_0&=aY^2+dYZ+cZ^2+Y^2Z+Y^2Z^2,\\
 L_2&=A+Y+Y^2+Z^2+3Y^2Z^2,
\end{align*}
separately homogenized. Here $A,a,c$ are each 1 or 2. If one
coordinate reduces to zero, $L_0=0$ forces the other to zero,
where $L_2=A$. At double infinity $L_0$ is one. If just $Y$
reduces to infinity the tests are
\[
 a+Z+Z^2=1+3Z^2=0.
\]
Eliminating $Z$ gives $(3a-1)^2+3=0$, impossible as the two
values are 7 and 28. If just $Z$ reduces to infinity one gets
$c+Y^2=1+3Y^2=0$, again impossible. Thus both coordinates are
units. In the middle coefficient $bYZ/11$ now has strictly
negative valuation and all remaining terms are integral. This
excludes a whole line in every direction.

\section{The two reductions}
In characteristic 13 or 17 the equation becomes
$x^2U(y,z)+G(y,z)=0$ where
\[
 U=1+y^2+z^2+2y^2z^2,\qquad
 G=y^2+3yz+2z^2+y^2z^2.
\]
The zero curve of $G$ is smooth on the torus, since in reciprocal
coordinates after division by $y^2z^2$ it has equation a nonsingular
binary quadratic plus one. On the finite axes its only zero is
the origin. At the edges $y=\infty$ and $z=\infty$ the equations
are $1+z^2=0$ and $2+y^2=0$, with simple roots. The double infinity
is off this curve. The curve of $U$ is smooth everywhere. At a
critical point on the torus we would have $y^2=z^2=-1/2$, where
$U=1/2$. The edges give $1+t^2$ or $1+2t^2$ with simple roots,
and all corner values are nonzero.

The two curves meet only on the torus by the same edge equations.
There take \'etale coordinates $u=y/z$, $v=z^2$. The equation
$G=0$ gives $v=-(u+1)(u+2)/u^2$. Substituting into $u^2U$ gives
\[
 u^4+9u^3+24u^2+21u+6 .
\]
Its discriminant, computed by the resultant with its derivative,
is $-2943=-27\cdot109$. In both characteristics all intersections
are transverse. For finite nonzero $x$ a singular point would
require $U=G=0$ by differentiation in $x$, contradicting
transversality in the remaining coordinates. At $x=\infty$ use
smoothness of $U$, and at $x=0$ use the calculation for $G$.

This leaves only $O$. In each ambient blowup chart divide the
equation by the square of the exceptional parameter. The
restriction to the exceptional plane is the conic $q=0$, smooth
in both characteristics. Thus a relative partial derivative is
nonzero along it. Off it we already proved smoothness on the
special fibre. Over the corresponding discrete valuation ring
the divided equations define a proper scheme and the closed
nonsmooth locus has proper image missing the closed point. It is
empty. This proves at once that \eqref{explicit} in characteristic
zero has only the node and that its resolution has good reduction
at 13 and 17.

For an auxiliary prime $\ell$ different from the residue
characteristic, the Kummer sequence embeds
$L\otimes\Q_\ell$ in $H^2_{\et}(S_{\ba\Q},\Q_\ell(1))$.
Smooth proper base change makes this representation unramified
at the prime in question \cite{LM}. Thus the field $E$ cut out
by the action on the divisor lattice is unramified at 13 and 17.
Each quadratic subfield of $F=\Q(\sqrt{13},\sqrt{17})$ ramifies
at one or both, so $E\cap F=\Q$. The local square tests are
$17\equiv4\bmod13$, $13\equiv8^2\bmod17$ and $17\equiv1\bmod8$,
with the unit argument of Lemma~\ref{chars} elsewhere. This
completes Theorem~\ref{main}.

\section{The centralizer on the marked surface}
The branch calculation below is specific to \eqref{explicit}.
It improves the finite bound in Lemma~\ref{plane}.

\begin{proposition}\label{central}
For \eqref{explicit}, if $f\in A$ and $f^*$ commutes with $j^*$
on $L$, then $f$ is $1$ or $j$. In particular $C_A(j)=\langle
j\rangle$, the action of $A$ on $L$ is faithful, and every
element of $A$ is defined over $E$.
\end{proposition}
\begin{proof}
Lemma~\ref{plane} and completeness of the pencils show that $f$
induces an automorphism of the $(y,z)$ base, possibly exchanging
the factors, preserving the branch curve and fixing the origin.
The tangent map there fixes individually the directions
$y+z=0$ and $y+2z=0$. Indeed on $D$ the fixed points of $j$
are $0,\infty$, fixed individually by $f$. They have $x=0$
in tangent coordinates and map to the indicated directions
under $[x:y:z]\mapsto[y:z]$. This map to directions is intrinsic
to the projection. Near $D$ the pullback of the maximal ideal
$(y,z)$ is generated by an exceptional parameter since the two
directions $y,z$ have no common zero on the conic. The map
therefore lifts locally to the blowup of the base at its origin,
and on its exceptional line the induced base action is the
projectivized derivative.

An antidiagonal derivative would act on $y/z$ by $u\mapsto c/u$,
which cannot fix both $-1,-2$. Hence the base automorphism
preserves the factors and has equal derivatives at zero on them.
Up to a constant the branch section of bidegree $(4,4)$ is
\begin{align*}
 P={}&(1+by+y^2+z^2+223y^2z^2)
       (y^2+3yz+2z^2+by^2z+y^2z^2)\\
    &-b^2(z^2+yz/11)^2/4 .
\end{align*}
This is the discriminant in $x$ up to a scalar. It is reduced at
the generic point of each branch component, since completing the
square locally at a double root would otherwise give a
codimension-one singularity of the normal cover. A fibre
coordinate moving the root away from infinity can always be
chosen there. Thus preservation of the branch set requires
proportionality of the transformed section.

On the axes the restrictions are
$y^2(1+by+y^2)$ and $z^2(2+(2-b^2/4)z^2)$. In reciprocal
coordinates the two base maps are affine with equal slopes.
Each preserves a pair of distinct roots, so both are identities
or both interchange the roots. The second possibility gives
\[
 y\longmapsto -y/(1+by),\qquad z\longmapsto -z.
\]
But $(1+by)^4P(-y/(1+by),-z)$ has the same quadratic term as $P$
and coefficient $5b$ at $y^2z$, where $P$ has $4b$. Hence the
base map is the identity. The quadratic field extension allows
only $1,j$ above it. As $j^*\ne1$, the kernel of the divisor
action is trivial. For $\gamma\in\Gamma_E$, $\,{}^\gamma f$ has
the same divisor action as $f$, proving the last assertion.
\end{proof}

\chapter{Recovering the descent datum of any companion}\label{sec:forms}

We give the argument over a number field $k$ so it can be used
again. Assume that $S$ has the properties of Chapter~\ref{sec:K3},
that $C_A(j)=\langle j\rangle$, and that a finite Galois extension
$E/k$ defines every element of $A$. Suppose also that $kF/k$ is
biquadratic and linearly disjoint from $E/k$, with the local
square property of Lemma~\ref{chars}. These hypotheses hold in
particular for \eqref{explicit} with $k=\Q$.

\section{From local conjugacy to three involutions}
Let $Y$ be an arbitrary companion. It becomes isomorphic to $W_1$
over $\bar k$. Indeed an isomorphism and inverse over the algebraic
closure of one completion spread out over a finitely generated
$\bar k$-subalgebra, after localization, and specialize at a closed
point. All identities involved are of finite presentation. Fixing
a geometric identification gives a cocycle
\[
 b_\gamma\in G=\ker(\mu:P\to\bar k^\times),\qquad
 b_{\gamma\delta}=b_\gamma\,{}^\gamma b_\delta .
\]
It has finite image since the identification and its inverse
are defined over a finite extension. At each place this cocycle
is equivalent to $J_\chi$ on a decomposition group. The equivalence
is through $G$ itself by the geometric base change assertion after
Proposition~\ref{isos}.

On $\Gamma_E$ both cocycles are homomorphisms, as that subgroup
acts trivially on $P$. For each $\gamma\in\Gamma_E$, $b_\gamma$
is conjugate in $G$ to $J_\chi(\gamma)$. Indeed take a common
finite quotient of $\Gamma_E$ carrying both homomorphisms.
Chebotarev over $E$ realizes every conjugacy class there by an
unramified Frobenius. Local comparison at a place of $E$ above
a place of $k$ gives the required conjugacy for that Frobenius,
and hence for every element in the class.

In particular the two homomorphisms have the same kernel. The
image of $b$ on $\Gamma_E$ is a four-group lying in $A^3$, since
$A^3$ is normal in $P$. Each nontrivial element has exactly two
nontrivial entries, both conjugate in $A$ to $j$. In each coordinate
the image has order at most two, as a four-group containing a
conjugate of $j$ would contradict its centralizer. Each nontrivial
projection thus contributes two nonidentity entries across the three
nonidentity elements. The total is six. All three projections are
nontrivial and their kernels are distinct, as each nonidentity
element has just one identity entry. These are exactly the three
characters of $\Gal(EF/E)$ other than zero, in some order.

Choose $p\in P$ to reorder these projections and conjugate the
three nontrivial values to $j$. Put
\[
 a=\mu(p),\qquad b'_\gamma=p b_\gamma\,{}^\gamma(p^{-1}).
\]
The map $p$ changes $W_1$ to $W_a$, so $b'_\gamma$ carries
$W_{\gamma(a)}$ to $W_a$. Allowing the centre to change is what
permits arbitrary individual conjugators. By construction
$b'_\delta=J_\chi(\delta)$ on $\Gamma_E$.

For $\gamma\in\Gamma_k$ and $\delta\in\Gamma_E$, normality of
$\Gamma_E$, the cocycle formula, and rationality of $j$ give
\[
 b'_\gamma J_\chi(\delta)(b'_\gamma)^{-1}
    = b'_{\gamma\delta\gamma^{-1}} = J_\chi(\delta).
\]
Here $\gamma\delta\gamma^{-1}$ acts trivially on $P$, which
justifies ordinary conjugation on the left. The centralizer in
$P$ of $J_\chi(\Gamma_E)$ is $\langle j\rangle^3$. Distinct
characters exclude permutations, and each coordinate must
centralize $j$. These centralizer elements are rational. Thus
$b'=J_\psi$ for three characters $\psi_i$ agreeing with the
ordered $\chi_i$ on $\Gamma_E$. Taking multipliers gives
\begin{equation}\label{signeq}
 a/\gamma(a)=(-1)^{\sum_i\psi_i(\gamma)} .
\end{equation}

\section{The determinant removes residual characters}
A priori the three differences $\psi_i-\chi_i$ can factor through
$\Gal(E/k)$. We show that all vanish.

\begin{lemma}\label{det}
On $H^2_{\et}(S_{\bar k},\Q_\ell(1))$ the determinant of $j^*$
is $-1$. For every $f\in A$ the determinant of $f^*$ is unchanged
under field conjugation of $f$.
\end{lemma}
\begin{proof}
The second assertion follows from functoriality of the Galois
representation. For the first, compare with singular cohomology
over $\C$. The involution negates a holomorphic volume form.
For example on the affine chart with equation $R(x,y,z)=0$
a generator from adjunction is represented by
$dy\wedge dz/R_x$, and the derivative of a quadratic takes
opposite values at the two roots. Crepancy preserves this
generator. Consequently the invariant rational subspace of
$H^2$ has type $(1,1)$ and is contained in the rational divisor
space by the Lefschetz $(1,1)$ theorem. The divisor lattice is
unchanged by this extension of algebraically closed fields,
by the discrete Picard scheme. Equation~\eqref{fixedplane} and
the invariant, nonisotropic class of $D$ give invariant dimension
three. The other $22-3=19$ directions have eigenvalue $-1$.
\end{proof}

For each place $v$ of $k$, let $\Gamma_v\subset\Gamma_k$ be a
decomposition subgroup. A local isomorphism to the normalized
model gives a $p_v\in P$ with
\[
 p_v J_\chi(\gamma)=J_\psi(\gamma)\,{}^\gamma p_v
 \qquad(\gamma\in\Gamma_v).
\]
In each projected equation take determinants as in
Lemma~\ref{det}. Cancellation gives
$\chi_i(\gamma)=\psi_{\sigma_v(i)}(\gamma)$ for the permutation
$\sigma_v$ of $p_v$. In particular the following equality holds
on each decomposition group and then, by Chebotarev on a joint
finite quotient, on all of $\Gamma_k$:
\[
 \sum_{i=1}^3(-1)^{\chi_i(\gamma)}
   =\sum_{i=1}^3(-1)^{\psi_i(\gamma)} .
\]
Orthogonality of distinct complex characters of a finite abelian
group gives equality of the two multisets. On $\Gamma_E$ the
characters were already matched in order and were distinct.
Hence $\psi_i=\chi_i$ for each $i$. Equation~\eqref{signeq}
now gives $a\in k^\times$. Every companion is represented by
an $X_a$ with the original ordered characters.

\section{The group of allowed multipliers}
Define
\begin{equation}\label{groupH}
 \begin{aligned}
 T_v&=\{p\in P:pJ_\chi(\gamma)=J_\chi(\gamma)\,{}^\gamma p
                              \text{ for all }\gamma\in\Gamma_v\},\\
 H&= k^\times\cap\bigcap_v\mu(T_v).
 \end{aligned}
\end{equation}
These are groups. The local test for $X_a$ is exactly membership
of $a$ in $\mu(T_v)$ by Proposition~\ref{isos}. In fact only
finitely many different tests occur up to field conjugation.
The actions and characters factor through $\Gal(EF/k)$, and
one needs only its cyclic subgroups and the decomposition groups
at the finitely many ramified places. All cyclic subgroups occur
up to conjugacy by Chebotarev. Conjugating the decomposition
group transports the test by field conjugation of $p$ and hence
preserves the test for rational $a$ over $k$.

For a global comparison $X_a\simeq X_{a'}$ with $a,a'\in k^\times$,
restriction to $\Gamma_E$ forces the recovered $p$ to lie in
$\langle j\rangle^3$. Its multiplier is a sign. Both signs are
attained by rational elements satisfying descent, and the kernel
has order four. This gives the bijection $H/\sign\simeq\cS_k(X_1)$
and exactly four rational automorphisms of every companion.
The point and the common open of Theorem~\ref{main} apply to
each. Over $EF$ each $a\in H$ is realized by the multiplier
of an $E$-defined element of $A$, which can be used in one factor.
This proves Theorem~\ref{normal}. For this argument in general
one also obtains
\[
 \cS_E((X_1)_E)\simeq\lambda(A)/\sign
\]
by repeating the proof with $E$ as the ground field. Every
multiplier now passes locally because every element of $A$ is
defined over $E$ and one factor is always untwisted locally.

For \eqref{explicit} the description \eqref{groupH} leaves a
specific surface problem, namely determining which extra
multipliers occur. We do not identify its $H$ with the subgroup
generated by $-1$ and $2$. We next give a different equation
for which this equality can be proved.

The description gives one further restriction without such
a computation. Under the bijections just proved, restriction
of companions from $\Q$ to $E$ is the inclusion
$H/\sign\hookrightarrow\lambda(A)/\sign$. Thus no two
rational companions of this example coalesce over the field
splitting the divisor lattice, even though all coalesce over
$EF$. Moreover the valuations at the rational primes embed
$H/\sign$ into $\bigoplus_p\Z$. In particular $H/\sign$ is
torsion-free. It is even free abelian, as a subgroup of a
free abelian group. The element represented by $2$ spans a
direct summand since its valuation at two is one.

\chapter{A rank-four model with an exact companion set}\label{sec:four}

Keep the same $q$, but from now on replace \eqref{explicit} by
\begin{equation}\label{four}
 \begin{aligned}
 0={}& q+x^2y+x^2z^2+x^2yz^2+x^2y^2z+x^2y^2z^2\\
     &-xyz(1+y)(1+z)+y^2z^2 .
 \end{aligned}
\end{equation}
Write $X_a^\star$ for the resulting twisted sixfolds. The next
statement uses a finite calculation in characteristic three.
The earlier theorems are independent of it.

\begin{theorem}\label{exact}
For \eqref{four} and $p=13,r=17$ the map
\[
 \Z\xrightarrow{\ \sim\ }\cS_\Q(X_1^\star),\qquad
 n\longmapsto[X_{2^n}^\star]_\Q
\]
is bijective. For every characteristic-zero field $K$ one has
\begin{equation}\label{exacttest}
 (X_{2^n}^\star)_K\simeq (X_{2^m}^\star)_K
 \quad\Longleftrightarrow\quad
 \begin{cases}
 n=m,\ \text{or}\\
 \{13,17,221\}\cap K^{\times 2}\ne\varnothing .
 \end{cases}
\end{equation}
The full geometric automorphism group of the reference variety
is finitely presented and has no classifying space with finite
three-skeleton.
\end{theorem}

\section{A Picard number certificate}
\begin{lemma}\label{rank}
Equation~\eqref{four} has just one ordinary node geometrically and
all three double projections are finite. Its resolution has good
reduction at three and geometric Picard number four.
\end{lemma}
\begin{proof}
We give the finite checks with their algorithms and intermediate
values. The accompanying file \texttt{verify.py} implements them
using only integer and polynomial arithmetic. We use the
Frobenius upper bound for the geometric Picard number as in
\cite{vL}. Only the inclusion of cycle classes into cohomology
is required.

Let $f$ denote the right side of \eqref{four} reduced modulo
three. In each of the eight standard affine charts form
$f_\epsilon$ by replacing $t$ with $1/t$ and multiplying by
$t^2$ for each inverted variable $t$. The Jacobian ideal
\[
 (f_\epsilon,\partial_x f_\epsilon,
 \partial_y f_\epsilon,\partial_z f_\epsilon)
\]
has reduced Gr\"obner basis $x,y,z$ on the original chart and
$1$ in each other chart. For each projection, on each of the
four base charts the three coefficients in the omitted variable
have unit ideal. For clarity, the following instructions over
$\F_3$ specify all the polynomial reductions. Use graded reverse
lexicographic order with the variables in displayed order.
\begin{quote}\small
For $I\subseteq\{x,y,z\}$ let $g(I)$ be the expanded result of
the inversions just specified. For each $I$, reduce the basis
of $(g(I),g(I)_x,g(I)_y,g(I)_z)$ in three variables. For each
$t\in\{x,y,z\}$ and $I\subseteq\{x,y,z\}\setminus\{t\}$ reduce
the basis of $([t^i]g(I):0\le i\le2)$ in the two remaining
variables. The counts of unit bases in the first and second loops
are respectively $7$ and $12$.
\end{quote}
The tangent conic $x^2+y^2-z^2=0$ is smooth in characteristic
three. The relative blowup argument used for \eqref{explicit}
therefore gives good reduction and excludes further singularities
in characteristic zero. A whole coordinate line in characteristic
zero would specialize to one by properness of the projection
base and vanishing of all three coefficients. This proves the
geometric claims.

Let $Q=3^d$. Write $f=A x^2+B x+C$ with coefficients separately
homogenized in $y,z$. For the quadratic character $\eta_Q$, with
$\eta_Q(0)=0$, set
\[
 s_d=\sum_{y,z\in\PP^1(\F_Q)}\eta_Q(B^2-4AC).
\]
Use representatives $(t:1)$ and $(1:0)$. The summand plus one
counts the projective roots of the nonzero binary quadratic,
including the case $A=0$. Thus the number of points on the
resolved surface is
\[
 (Q+1)^2+s_d+Q=1+Q^2+4Q+(s_d-Q),
\]
since the split exceptional conic replaces one point. The four
classes in \eqref{gram} give a nondegenerate subspace in
second cohomology on which geometric Frobenius acts by 3 before
Tate twist. By smooth proper base change, comparison, and the
Lefschetz trace formula, the traces of the $d$-th powers on its
18-dimensional orthogonal complement are $t_d=s_d-Q$. The
following table gives the sums, along with field data for repeating
the computation.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$d$& $Q$ & $m_d$ & $s_d$ & $t_d$\\
\midrule
1 & 3     & 2  & 2      & $-1$\\
2 & 9     & 4  & $-2$   & $-11$\\
3 & 27    & 5  & $-10$  & $-37$\\
4 & 81    & 4  & $-14$  & $-95$\\
5 & 243   & 5  & 1217   & 974\\
6 & 729   & 4  & $-1412$& $-2141$\\
7 & 2187  & 11 & $-3316$& $-5503$\\
8 & 6561  & 28 & $-36902$& $-43463$\\
9 & 19683 & 41 & $-11125$& $-30808$\\
\bottomrule
\end{tabular}
\end{center}

Here an integer $m=\sum m_i3^i$ denotes the polynomial
$\sum m_i U^i$. Compute modulo $U^d-m_d(U)$ in $\F_3[U]$.
In each row the powers of $U$ from exponent 0 to $Q-2$ run
through all nonzero elements and $U^{Q-1}=1$. This also checks
the field construction. Store $(-1)^i$ at $U^i$ and zero at zero
to obtain the character table. For each $y,z$ evaluate the
three coefficients and add the entry at $B^2-AC$. For efficiency
one may iterate over Frobenius orbits of $y$, multiplying each
row sum over $z$ by the length of that orbit. The sum is constant
on the orbit by replacing $z$ by $z^3$. An independent check
using the projection forgetting $y$ gives the same table. In
finite $x,z$ coordinates the coefficients for this check are
\begin{align*}
 A'&=(x^2-x)(z+z^2)+1+z^2,\\
 B'&=x^2(1+z^2)-x(z+z^2),\\
 C'&=x^2(1+z^2)-z^2 .
\end{align*}
The verifier uses this second projection and bihomogenizes
$A',B',C'$ for the two infinite edges.

Let $R$ be geometric Frobenius divided by 3 on the complement
and write $\det(1-TR)=\sum_{i=0}^{18}c_iT^i$. From $c_0=1$,
Newton's recursion gives
\begin{align*}
 c_n&=-\frac1n\sum_{i=1}^n c_{n-i}t_i/3^i,\\
 (3c_0,\ldots,3c_9)&=(3,1,2,2,2,-1,2,1,3,2).
\end{align*}
The operator $R$ is orthogonal for the cup product, so
$c_{18-i}=\det(R)c_i$ with determinant $\pm1$. The nonzero
middle coefficient forces the plus sign. Put
$P(T)=3\det(1-TR)$. This primitive integral polynomial is
irreducible modulo 13. One verification uses residues
$r_i=T^{13^i}\bmod P$ in $\F_{13}[T]$. Start at $r_0=T$ and
raise to the thirteenth power and reduce at each step. In
ascending coefficient order the intermediate residues are
{\small
\begin{align*}
 r_6&=(8,2,3,8,3,5,8,11,5,8,1,12,6,4,9,8,9),\\
 r_9&=(4,8,8,8,9,8,4,12,8,12,4,8,9,8,8,8,4,12).
\end{align*}}
One gets $r_{18}=T$ and
$\gcd(P,r_6-T)=\gcd(P,r_9-T)=1$. Every irreducible factor
must therefore have degree dividing 18 and dividing neither
6 nor 9, so it has degree 18. The degree is unchanged modulo 13.
It follows that $P$ is irreducible over $\Q$, and its leading
coefficient three excludes a cyclotomic polynomial.

Finally geometric divisor classes in characteristic zero inject by
Kummer into the twisted second cohomology, which is unramified at
three for $\ell\ne3$. Their Galois action has finite image, so
Frobenius eigenvalues on their span after twisting are roots of
unity. The orthogonal complement above has none. This bounds
the geometric rank by four, and \eqref{gram} gives equality.
\end{proof}

\section{The entire stabilizer of the exceptional curve}
\begin{proposition}\label{allA}
For \eqref{four} the geometric subgroup preserving $D$ is
\[
 \Aut(S,D)=\langle\tau_1,\tau_2,\tau_3\rangle
       \simeq C_2*C_2*C_2 .
\]
All its elements are rational. The group $A$ is its index-two
subgroup preserving $0$ and $\infty$ individually, with
$\lambda(A)=\{\pm2^n:n\in\Z\}$ and $C_A(j)=\langle j\rangle$.
\end{proposition}
\begin{proof}
Put $M=\sum\Z H_i$ and $H_0=\sum H_i$. By Lemma~\ref{rank},
$M_\Q=D^\perp$ inside $L$. In fact $M$ is saturated. Its determinant
is 16 by \eqref{gram}. An enlargement of finite index would have
index with square dividing 16 and give an integral half-sum
of a nonempty subset of the basis modulo $M$. The singletons
are excluded by primitivity. The half-sums of two and three
have odd square, impossible on the even K3 lattice.

For an automorphism preserving $D$, the pullback of $H_0$ is
$\sum v_iH_i$ for integers $v_i$. Its square and its positive
intersection with the big nef class $H_0$ give
\[
 \sum_{i<l}v_i v_l=3,\qquad \sum_i v_i>0.
\]
If $v_i<0$, applying \eqref{reflection} decreases the sum by
$-2v_i>0$ while keeping it positive. The process ends. The
nonnegative solutions up to permutation are $(1,1,1)$ and
$(0,1,3)$. The latter pairs to two with an element of $M$,
whereas $H_0$ pairs in multiples of four and the action on $M$
is an integral isometry. We have thus reduced to an automorphism
fixing $H_0$. It permutes the $H_i$, since an integral isotropic
vector in $M$ pairing to four with $H_0$ has coefficient sum and
sum of squares both one. Completeness of the pencils implies a
symmetry of the ambient product preserving the equation and
fixing its unique singular point.

We check that this symmetry is trivial. Write the three substitutions
as scaled coordinates after permutation, each divided by
$1+u_i t_i$ for the corresponding source coordinate $t_i$.
Clearing denominators uses $\prod(1+u_i t_i)^2$ and the result
must be a scalar multiple of the equation. Its quadratic part
shows that $x$ is fixed as a direction since $yz$ is the only
mixed term. After dividing by the scalar, the quadratic terms
before denominator correction are precisely $q$. Write the
denominators in source order as $1+u x,1+v y,1+w z$. The cubic
terms of \eqref{four} are $x^2y-xyz$. They contribute nothing
to the coefficients of $xy^2,y^2z,yz^2$ even after a possible
exchange of $y,z$. Their coefficients coming from the quadratic
part after clearing denominators are respectively
\[
 2u,\qquad 2w+3v,\qquad 4v+3w .
\]
All must vanish, so $u=v=w=0$. The $x^2y$ term now forbids
exchange. For a diagonal substitution $(\alpha x,\beta y,\gamma z)$
comparison with $q$ gives $\beta=\gamma$, $\alpha^2=\beta^2$.
The coefficients of $x^2y$ and $xyz$ give $\beta=1$ and
$\alpha=1$. This finishes generation.

For freeness, on applying a first reflection to $(1,1,1)$ the
reflected entry is negative and the other two strictly exceed
its absolute value. Applying a different reflection preserves
this pattern with the new negative entry, by
\eqref{reflection}. A nonempty reduced word cannot fix $H_0$.
This proves the free product presentation. The actions on $D$
all preserve the pair $\{0,\infty\}$, with $\tau_2,\tau_3$
exchanging them. The subgroup preserving both is generated by
\[
 j,\qquad j'=\tau_2j\tau_2,\qquad h=\tau_3\tau_2
\]
and has presentation $C_2*C_2*\Z$ in that order. Indeed adjoining
an involution interchanging $j,j'$ and inverting $h$ to this
free product recovers the displayed three-involution group by
taking $\tau_2$ to be that involution and $\tau_3=h\tau_2$.
The multipliers on the three generators are $-1,-1,2$.
The centralizer assertion follows by free-product normal form.
\end{proof}

\begin{proof}[Proof of the classification and field test in Theorem~\ref{exact}]
Apply Chapter~\ref{sec:forms} with $E=k=\Q$. The group of
multipliers is already $\{\pm2^n:n\in\Z\}$ and every multiplier
is available on an untwisted factor at each place. Quotienting
by the signs gives the bijection. In particular the companion
set is exhausted by the displayed sequence.

For the arbitrary field assertion, every geometric factor map
is rational by Proposition~\ref{allA}. Thus \eqref{desc} now
says that $f_i$ intertwines the indicated powers of $j$ for the
two characters. One power being the identity forces the other
to be the identity. Hence the characters match, even when the
base field is large. If none is trivial then the joint image is
the full four-group, and every $f_i$ centralizes $j$. The
multiplier of each is a sign. The quotient $2^{m-n}$ must be
one. If some character is trivial, the local construction by a
power of $h$ works over this field.
\end{proof}

The same argument gives an explicit example over each number
field with no need to find a divisor splitting field. Choose
$p,r$ as in Lemma~\ref{chars} for a normal closure of the
field. Replace $13,17,221$ by $p,r,pr$ in the theorem.
No coefficient of the K3 surface needs to be changed.

\chapter{A finite presentation and the obstruction in degree three}
\label{sec:group}

We complete Theorem~\ref{exact} by computing a finite-index
subgroup of the full geometric automorphism group
\[
 G=\ker(\mu:A^3\rtimes\mathfrak S_3\longrightarrow\Q^\times).
\]
This group is written using the untwisted model $W_1$. The
Galois action for $X_1^\star$ on its geometric automorphism group
is by conjugation by $J_\chi$. The abstract group calculation
is independent of this latter action.

\section{Passage to three free groups}
Write $\lambda(g)=(-1)^{e(g)}2^{\nu(g)}$, with $e(g)\in\F_2$
and $\nu(g)\in\Z$. Let $U=\ker e$ in $A$. By
Proposition~\ref{allA} it is free on three generators
\[
 a=h,\qquad b_0=jh j,\qquad c_0=j'j.
\]
Indeed adjoining $j$ as an involution interchanging $a,b_0$
and inverting $c_0$ in the free group recovers $A$, since
$j'=c_0j$. The change of basis $b=b_0a^{-1}$, $c=c_0$ leaves
$a$ of exponent one and gives two generators of exponent zero.
Thus $G$ contains as a finite-index subgroup
\[
 B=\ker\bigl(\nu_1+\nu_2+\nu_3:U^3\longrightarrow\Z\bigr).
\]
The index is $6\cdot4=24$, accounting for a permutation and an
even sign triple. Every such combination occurs, using $j$ on
the negative entries. In fact $G=B\rtimes
(\Vfour\rtimes\mathfrak S_3)$. This is a version of the kernel
construction of Stallings and Bieri \cite{Stallings}.

\section{An explicit finite presentation of the kernel}
In each factor write $a_i,b_i,c_i$ for the above free basis.
The kernel of $\nu_i$ is freely generated by the symbols
\[
 b_{i,n}=a_i^n b_i a_i^{-n},\qquad
 c_{i,n}=a_i^n c_i a_i^{-n},\qquad n\in\Z .
\]
This follows either by collecting the $a_i$ letters in a reduced
word or by lifting the bouquet of three circles to the infinite
cyclic cover with a line of $a_i$-edges. Denote this kernel by
$K_i$. Write
\[
 L_0=\{(t_1,t_2,t_3)\in\Z^3:t_1+t_2+t_3=0\}.
\]
Taking $(a_1^{t_1},a_2^{t_2},a_3^{t_3})$ gives a splitting
\[
 B=(K_1\times K_2\times K_3)\rtimes L_0 ,
\]
where $t$ translates the indices in factor $i$ by $t_i$.

Use two generators for $L_0$, for example $(1,0,-1),(0,1,-1)$,
and six generators $b_i,c_i$ at index zero. Impose these finite
relations.
\begin{enumerate}
\item The two generators of $L_0$ commute.
\item For each $i$, a generator of $\{t\in L_0:t_i=0\}$ commutes
with $b_i,c_i$.
\item Each of $b_i,c_i$ commutes with each of $b_l,c_l$ if
$i<l$.
\end{enumerate}
All these hold in $B$. To check sufficiency inside the group
they present, define $b_{i,n},c_{i,n}$ by conjugating with
any $t\in L_0$ with $t_i=n$. The second set of relations makes
these well defined. For $i\ne l$ the pair $(t_i,t_l)$ ranges
over all of $\Z^2$, with the third coordinate absorbing the
sum. Thus the last relations imply all cross commutations at
arbitrary indices. The free presentations of the $K_i$ now
give a homomorphism from their product into the presented group,
equivariant for the shifts. Extending by $L_0$ gives an inverse
to the natural map onto $B$ on each generator. This proves finite
presentability, and the finite semidirect extension $G$ is
finitely presented as well.

\section{A homological obstruction}
Let $R_i$ be the bouquet of three circles with loops
$a_i,b_i,c_i$. Its universal cover is a tree. The cover of
$R_1\times R_2\times R_3$ for the subgroup $B$ is therefore a
three-dimensional classifying space for $B$. Its deck group is
$\Z$. The subtorus consisting of the three $b_i$ loops lifts
homeomorphically at each integer level, since all its generators
map to zero. The fundamental cellular three-cycles of these lifts
have disjoint sets of top cells. They are linearly independent
in cellular homology, because there are no four-cells. Thus
$H_3(B,\Z)$ has infinite rank.

A classifying space with finite three-skeleton has finitely
generated third homology, as the subgroup of cycles in its finite
rank free group of three-chains is finitely generated. If $G$
had such a space then its finite cover corresponding to $B$
would also have finite three-skeleton. This contradiction proves
the final assertion of Theorem~\ref{exact}. In particular,
finite presentability of the geometric automorphism group is
compatible with infinitely many companions even when the
group embeds up to finite index in a product of three free
groups.

\chapter{All three-character comparisons and changes of field}
\label{sec:field}

Use the rank-four surface \eqref{four} throughout this chapter.
We classify the effects of changing the characters, the ground
field, the set of places and the reference parameter. This also
distinguishes the disappearance of a particular obstruction under
extension from the appearance of new forms after extension.

\section{A test without the local hypothesis}
Take any field $k$ of characteristic zero. Use three characters
$\xi=(\xi_1,\xi_2,\xi_3)$ of $\Gamma_k$ with zero sum, allowing
zero and repeated characters. Define
\[
 X(a,\xi)=(W_a,J_\xi),\qquad a\in k^\times ,
\]
where the right side denotes effective descent. Let $s(\xi)$ be
the dimension of the span of the three characters over $\F_2$.
There are only three possibilities.
\begin{itemize}
\item For $s=0$ all entries are zero.
\item For $s=1$ there are two copies of the same nonzero character
and one zero entry.
\item For $s=2$ the entries are the three distinct nonzero
characters of a two-dimensional character space.
\end{itemize}
In particular having no trivial entry is equivalent to $s=2$.
We put $\Lambda=\sign\cdot 2^\Z$, interpreted in $k^\times$ by
the prime subfield.

\begin{proposition}\label{fieldtest}
There is an isomorphism $X(a,\xi)\simeq_k X(a',\xi')$ if and
only if the multisets of characters coincide and
\[
 a'/a\in
 \begin{cases}
 \Lambda &\text{if }s(\xi)\le 1,\\
 \sign &\text{if }s(\xi)=2.
 \end{cases}
\]
\end{proposition}
\begin{proof}
The recovery proposition gives geometric components $f_i\in A$,
all defined over $\Q$. In the equivariance equation the exponents
$\xi_i$ and $\xi'_{\sigma(i)}$ must be equal, since conjugation
preserves the identity. In any active coordinate, meaning one
where the character is nonzero on the comparison group, the
component must belong to $C_A(j)=\langle j\rangle$. Conversely
any such component commutes with all required powers. On an
inactive coordinate any element of $A$ is possible. Thus every
allowed product multiplier occurs, and these are exactly the
displayed subgroups. The product and permutation then lift over
$k$.
\end{proof}

One may think of the quotient $k^\times/\Lambda$ as specifying
the geometric isomorphism class among these parameters. In
particular the parameter family is far from constant after
extension to an algebraic closure. The geometric equivalence
class of a single parameter contains a Zariski dense subset of
the torus, but it need not be the entire torus. For example,
the fibres at $1$ and $3$ are not geometrically isomorphic.
Every fibre has infinitely many distinct parameter values giving
that same geometric class. This is consistent with finiteness
of the stabilizer of each ample class because the comparisons
can change the ample class.

\section{Almost all places and every place}
For a number field $k$ define $\cS_k^{\mathrm{ae}}(X)$ by requiring
isomorphism at all but finitely many places, with the exceptional
set allowed to depend on the companion. For $\xi$ of rank two
write
\[
 R(\xi)=\{v:s(\xi|_{\Gamma_v})=2\}.
\]
This set is finite. Indeed the characters cut out a biquadratic
extension, whose decomposition group is cyclic at any unramified
place, and an archimedean decomposition group is cyclic as well.

\begin{theorem}\label{weak}
For any $a_0\in k^\times$ put $X=X(a_0,\xi)$.
If $s(\xi)\le1$, both $\cS_k(X)$ and $\cS_k^{\mathrm{ae}}(X)$
are singletons. If $s(\xi)=2$, there is a bijection
\[
 \Z\longrightarrow\cS_k^{\mathrm{ae}}(X),\qquad
 n\longmapsto[X(a_0 2^n,\xi)]_k .
\]
Within this set, $\cS_k(X)$ is everything for $R(\xi)=\varnothing$
and consists only of the reference class otherwise. More
precisely two distinct indices give local isomorphism at exactly
the places outside $R(\xi)$.
\end{theorem}
\begin{proof}
Any candidate in the almost-everywhere set becomes isomorphic
over $\bar k$ to $W_{a_0}$. Its cocycle relative to this
untwisted variety is a homomorphism $\rho:\Gamma_k\to G$ of
finite image since every element of $G$ is rational. By choosing
unramified Frobenius elements outside the exceptional finite set,
the Chebotarev argument in Chapter~\ref{sec:forms} gives
\[
 \rho(\gamma)\sim_G J_\xi(\gamma)
       \qquad\text{for each }\gamma\in\Gamma_k .
\]
If $s\le1$, the common kernel has quotient of order one or two.
Conjugacy on a single generator is simultaneous conjugacy on
the entire quotient. Thus the almost-everywhere set is a singleton.

If $s=2$, the argument counting nonidentity entries in
Chapter~\ref{sec:forms} applies directly with $E=k$. It gives
a product map $p\in P$ simultaneously conjugating $\rho$ to
$J_\xi$. This changes the centre to parameter $a_0\mu(p)$ with
$\mu(p)\in\Lambda$. The proof so far used only comparison
outside a finite set. Proposition~\ref{fieldtest} now identifies
global classes up to a sign in this multiplier, giving the
integer indices, and supplies the precise comparison at every
place. In particular all the displayed classes do agree outside
the finite set $R(\xi)$.
\end{proof}

\begin{corollary}\label{missing}
For a prescribed finite set $T_0$ of places omit exactly the tests
in $T_0$. In the rank-two case the resulting comparison set is
the integer family if $R(\xi)\subseteq T_0$ and a singleton
otherwise.
\end{corollary}
\begin{proof}
The set lies within the almost-everywhere set. The last assertion
of Theorem~\ref{weak} applies to each remaining test.
\end{proof}

Consider the characters of $2,3,6$ over $\Q$. At three, the class
of $2$ is a nonsquare unit and $3$ has odd valuation. These are
independent. At two, the class of $3$ is a nonsquare unit and
the class of $2$ has odd valuation. At all other finite places
both are units and the prime is odd, and at infinity both are
squares. Thus $R(\xi)=\{2,3\}$. A single test at either of these
places cuts the entire almost-everywhere class down to one
element. Omitting both yields infinitely many alternatives. The
rank-two hypothesis alone cannot guarantee infinitely many
companions.

\section{Restriction maps}
Let $L/k$ be a finite extension of number fields, and let
$F_\xi/k$ be the splitting field of the ordered characters, of
degree $2^{s(\xi)}$. For the integer family, if it occurs over
$k$, restriction on indices is exactly
\[
 n\longmapsto
 \begin{cases}
 n & L\cap F_\xi=k,\\
 0 & L\cap F_\xi\ne k .
 \end{cases}
\]
In the second case the target companion set is a singleton.
Indeed $F_\xi/k$ is Galois, so the restricted image has order
$[F_\xi:L\cap F_\xi]$. The integer labels simply compare
the same rational factor $2^n$ relative to $a_0$. The local
square condition is inherited by all extensions.

There is a second possibility if $R(\xi)$ was initially
nonempty. A base change can create infinitely many companions
of a reference having just one over the ground field. Here is
a precise existence statement.

\begin{proposition}\label{gain}
If $s(\xi)=2$ there exists a quadratic extension $L/k$ such
that $L\cap F_\xi=k$ and $R(\xi|_{\Gamma_L})=\varnothing$.
Thus every rank-two reference has the integer companion set
after some quadratic base change.
\end{proposition}
\begin{proof}
For each $v\in R(\xi)$ choose one nonzero square class defining
a quadratic subextension of the biquadratic local field at $v$.
Choose a new nonarchimedean place $w$ unramified in $F_\xi$.
By weak approximation there is $d\in k^\times$ in all the
prescribed local square classes and with valuation one at $w$.
The square classes are open in each local multiplicative group
by Hensel's lemma, including at dyadic places by taking a
sufficiently small neighbourhood. The extension $k(\sqrt d)$
is quadratic and ramifies at $w$, so is disjoint from $F_\xi$.
At a place of $R(\xi)$ it realizes the chosen quadratic field
and kills one of the characters locally. Elsewhere at least one
was already zero locally. Take $L=k(\sqrt d)$.
\end{proof}

For $2,3,6$ take $L=\Q(\sqrt{146})$. The unit $146/2=73$
is a square at both two and three, and ramification at $73$
gives disjointness. As a comparison, $L=\Q(\sqrt{26})$ kills
the class of $2$ at three but leaves full rank at two. Indeed
at two the square class of $26$ has odd valuation, and neither
$26/2=13$ nor $26/6=13/3$ is a square unit, having residues
5 and 7 modulo eight. Thus this latter disjoint extension
leaves the companion set a singleton.

\section{Rational automorphism groups after extension}
The same test describes the rational automorphisms. In this
paragraph the group $G$ is still the full geometric group of the
untwisted blowup. For a field $K/k$, let $s_K$ be the rank of
the restricted triple. By \eqref{desc} the automorphism group
over $K$ of $X(a,\xi)$ is the centralizer in $G$ of the
restricted image of $J_\xi$.

\begin{proposition}
The three possibilities for the rational automorphism group,
in decreasing order of $s_K$, are
\[
 \begin{array}{c|l}
 s_K & \Aut_K(X(a,\xi)_K)\\ \hline
 2 & \Vfour\\
 1 & \{(j^u,j^v,g):g\in A,\
          \lambda(g)=(-1)^{u+v}\}\rtimes\mathfrak S_2\\
 0 & G .
 \end{array}
\]
In the middle row reorder the factors so the third is inactive
and let $\mathfrak S_2$ interchange the first two entries.
This middle group is not finitely generated.
\end{proposition}
\begin{proof}
In rank two all characters are distinct and active. The first
row follows as before. In rank one the two active characters
coincide and can be interchanged. Their entries must centralize
$j$, while the inactive entry is arbitrary subject to the
multiplier relation. In rank zero there is no restriction.
For rank one projection onto the third factor has image
$\ker\nu$ in $A$, since both signs can be supplied by $u,v$.
This group contains $\ker\nu\cap U$ with index two, and that
subgroup is free of countably infinite rank by the basis in
Chapter~\ref{sec:group}. A finite-index subgroup of a finitely
generated group is finitely generated by Schreier's method, so
the quotient and hence the original middle group cannot be
finitely generated.
\end{proof}

Along a tower from the ground field to a quadratic subfield of
$F_\xi$ and then to $F_\xi$, finite generation is therefore lost
and recovered. This holds for the same variety. The full
geometric group is unchanged along the tower.

\chapter{Cyclic conjugacy and finite quotients}
\label{sec:profinite}

The integer indexing permits a comparison with tests on finite
quotients of the automorphism group. We work over the ground
field of Theorem~\ref{exact}, with $G$ always computed on
$W_1$. Write $V=\Vfour$ and regard $J:V\to G$ as the embedding
given by powers of $j$. The geometric identification from the
fibre at $2^n$ back to the reference uses
\[
 q_n=(h^{-n},1,1)\in P,\qquad \eta_n(v)=q_n J(v) q_n^{-1}.
\]
The homomorphism $\eta_n$ takes values in $G$ since $G$ is a
normal subgroup of $P$. Its multiplier is one on each argument,
although $\mu(q_n)=2^{-n}$. This distinction accounts for the
obstruction to conjugating all the $\eta_n$ inside $G$.

\section{Individual and simultaneous conjugacy}
Two homomorphisms out of $V$ are simultaneously conjugate if
one element carries the value of the first to the value of
the second for every argument, with no change of basis in $V$.
Every cyclic subgroup of $V$ misses a coordinate, in the sense
that its elements are zero there. For any such subgroup $D_0$
the restrictions of $\eta_n$ and $\eta_m$ are conjugate in $G$.
Indeed take $r$ with the single entry $h^{m-n}$ in a missed
coordinate and form
\[
 q_m r q_n^{-1}.
\]
The product has multiplier one, and $r$ centralizes $J(D_0)$.
If the whole of $V$ is required, a simultaneous conjugator
would instead give $q_m^{-1}g q_n\in C_P(J(V))=\langle j\rangle^3$.
Its multiplier would be $2^{m-n}$, so $m=n$. More generally we
have the following purely group-theoretic classification.

\begin{proposition}
Let $\rho:V\to G$ have the property that for every $v\in V$
the elements $\rho(v)$ and $J(v)$ are conjugate in $G$. Then
$\rho$ is simultaneously conjugate in $G$ to exactly one
$\eta_n$.
\end{proposition}
\begin{proof}
As in Chapter~\ref{sec:forms}, each coordinate sees a subgroup
of order two, and the three kernels in $V$ are precisely its
three subgroups of order two. Reorder and conjugate independently
to get $\rho=pJp^{-1}$ for $p\in P$. Replacing $p$ on the right
by any element of $\langle j\rangle^3$ preserves the expression
and allows the multiplier to be chosen positive. Write it as
$2^{-n}$. Then $p q_n^{-1}\in G$ conjugates $\eta_n$ to $\rho$.
Uniqueness was proved above.
\end{proof}

For a number field with the local splitting property, the map
from its absolute Galois group to $V$ gives a homomorphism
problem of precisely this type. The elementwise tests are
exactly the cyclic restrictions. They are weaker than the
test in the next section.

\section{A quotient that reads the integer modulo any modulus}
Let $d\ge2$ and let $C_d=\Z/d$. Write
\[
 L_d=\F_2^{C_d}\rtimes C_d
\]
with $C_d$ translating the coordinate set. Write $\delta_s$
for the function supported at $s$ with value one there. The
presentation $A=\langle j,j',h\mid j^2=(j')^2=1\rangle$ gives
a homomorphism
\[
 \theta_d:A\to L_d,\qquad
 j,j'\mapsto(\delta_0,0),\qquad h\mapsto(0,1).
\]
The second entry of the image is $\nu\bmod d$. Apply this in
all factors and keep the permutation to define a quotient
\[
 \pi_d:G\to G_d\subset L_d^3\rtimes\mathfrak S_3
\]
with $G_d$ the image.

\begin{theorem}\label{modd}
The two maps $\pi_d\eta_n,\pi_d\eta_m$ are simultaneously
conjugate in $G_d$ if and only if $n\equiv m\bmod d$.
Consequently the original $\eta_n,\eta_m$ are simultaneously
conjugate in the profinite completion of $G$ exactly when $n=m$.
\end{theorem}
\begin{proof}
The three components of $\pi_d\eta_n$ are the identity or
indicators, with nonzero values respectively
$\delta_{-n},\delta_0,\delta_0$. Conjugation by an element of
$L_d$ translates each indicator by its second entry, since the
indicator subgroup is abelian. A permutation in a proposed
conjugator must preserve all three kernels as maps on $V$, hence
must be the identity. Thus the three required translations in
$C_d$ are $n-m,0,0$. Every element of $G_d$ has translation sum
zero because its lift in $G$ has exponent sum zero. This proves
necessity. If the congruence holds, the two homomorphisms to
$G_d$ are identical. Distinct integers differ modulo some $d$,
so conjugation in the completion is excluded by this one
quotient. Equality gives the converse.
\end{proof}

More generally, simultaneous conjugacy for a
finite collection of elements in every finite quotient is
equivalent to conjugacy of that collection in the completion.
Indeed the inverse images in $\widehat G$ of the possible
conjugators are closed, and taking the joint image in a finite
product gives the finite intersection property. Compactness
then supplies a single conjugator.

\begin{corollary}
For $n\ne m$ there is a detecting quotient of order at most
$6(d\,2^d)^3$ with $d\le |m-n|+1$. Conversely, for each
integer $B>0$ there are infinitely many distinct indices
indistinguishable from the reference by simultaneous conjugacy
in every quotient of order at most $B$.
\end{corollary}
\begin{proof}
For the first assertion take $d=|m-n|+1$ and use the ambient
order. For the second, the elements $q_n$ do not themselves
usually belong to $G$, so their orders in a quotient of $G$
cannot be used. Instead put $t=(h,h^{-1},1)\in G$ and use
a separate expression at each generator of $V$. Choose the basis
$(1,0,1),(0,1,1)$ of $V$. At the first argument $\eta_n$ is
$t^{-n}J(1,0,1)t^n$, since the extra second factor centralizes
the identity. At the second argument $\eta_n$ equals $J$.
For any $n$ divisible by $\operatorname{lcm}(1,\ldots,B)$ both
values therefore equal those of $J$ in every such quotient.
\end{proof}

This also gives continuity of the family of homomorphisms
in the following concrete sense. In $\widehat G$ the powers of
$t$ extend continuously from integers to profinite integers
by their compatible exponents in finite images. For
$\alpha\in\widehat\Z$ define the two values by the formula in the
proof, using $t^{-\alpha}$ and $t^\alpha$. These give a
homomorphism $V\to\widehat G$, as all defining relations follow
by continuity from integral indices. Two such homomorphisms
are simultaneously conjugate only for the same $\alpha$ by
Theorem~\ref{modd} applied at every modulus. On each cyclic
subgroup their restrictions remain conjugate by closedness of
the conjugacy relation in a compact group. In detail, that
relation is the image of the compact set $\widehat G^2$ under
$(g,x)\mapsto (x,gxg^{-1})$. Thus the local conjugacy
phenomenon persists on an entire profinite family. No geometric
varieties are assigned to nonintegral profinite indices here.

\section{Why congruent parameters are a different test}
Let $N$ be as in Chapter~\ref{sec:local} and enlarge it to
include every denominator needed for \eqref{four}. Reduction
of the projective models at a fixed modulus $M$ prime to $N$
can identify two fibres simply because $2^n$ and $2^m$ coincide
in $(\Z/M)^\times$. In fact the integral isomorphisms over
$\Z_p$ for every $p\nmid N$ give comparisons for every $M$
by the Chinese remainder theorem, without requiring equal
parameters. They also give comparisons over every algebra
of positive characteristic over $\Z[1/N]$ by base change from
the characteristic of that algebra.

The group quotient $\pi_d$ instead tests for one conjugator
of three involution values subject to their common exponent
constraint. It is a quotient of the characteristic-zero
automorphism group. There is no reason for this quotient to
come from a reduction of the variety. We have proved an
explicit separation between the two tests. For every two
distinct indices all good integral comparisons succeed and
some finite group quotient obstructs simultaneous conjugacy.
This explains why results about finite quotients of a discrete
automorphism group do not by themselves settle questions
about integral models, and conversely.

\chapter{The least size of a comparison on divisor classes}
\label{sec:degree}

Every pair of distinct integer indices of Theorem~\ref{exact}
admits local isomorphisms at every place. How far must these
isomorphisms move the divisor classes? This question has a
quantitative answer. We give an exact minimum using the
coordinate embedding of the nodal models, then describe its
relation to polarizations on the smooth varieties.

\section{One factor and a reduced word}
Retain the rank-four surface. Put $H_0=H_1+H_2+H_3$ as before
and let $\ell(g)$ denote word length in the three involutions
$\tau_i$ of $\Aut(S,D)$. Define
\[
 d(g)=\frac{H_0\cdot g^*H_0-H_0^2}{8}.
\]
The normalization is chosen so that a single involution has
$d=1$. Neither $H_0$ nor $d$ is required to be invariant under
an arbitrary reidentification of the surface. The coordinate
pencils are fixed in the definition.

\begin{lemma}\label{cost}
For any $g\in\Aut(S,D)$,
\[
 d(g)\ge \ell(g)^2 .
\]
Equality holds for the empty word and for every reduced word
alternating between two fixed letters. For $g\in A$,
\[
 \ell(g)\ge2|\nu(g)|,\qquad d(g)\ge4\nu(g)^2,
\]
and $g=h^r$ attains both bounds at $\nu(g)=r$.
\end{lemma}
\begin{proof}
Apply the reflections in pullback order to the initial vector
$(1,1,1)$ in the basis of $M$. For a word of length $l$ let
$m_i$ denote the entry about to be negated at step $i$.
Initially $m_1=1$. Just after the first step the two positive
entries are both 3. We claim that just after each step the
two positive entries are at least $m_i+2$. Indeed
$m_{i+1}\ge m_i+2$ since the next index differs. At that next
step the previous negative entry becomes
$2m_{i+1}-m_i\ge m_{i+1}+2$, and the unused positive entry
increases by $2m_{i+1}$. This proves the claim by induction.
Thus $m_i\ge2i-1$. In an alternating word the updated previous
negative entry is exactly the next entry to be negated, so
equality holds throughout.

At a step with entry $m_i$ the coefficient sum increases by
$2m_i$. Since $H_0$ pairs with each $H_i$ to four, we obtain
\[
 d(g)=\sum_{i=1}^l m_i\ \ge\ \sum_{i=1}^l(2i-1)=l^2.
\]
On $D$ the first involution only changes sign and the other
two act by inversion with factors 1 and 2. The number of
inversions in a word for $g\in A$ is even. Pair them in
order, ignoring signs. Each pair contributes at most one in
absolute value to the final exponent of 2. This proves the
length bound. The words for $h^r$ are alternating and have
exactly $2|r|$ inversions.
\end{proof}

The relation to intersection degrees on the product is direct.
Let $\mathcal H$ be the sum of the three factor classes $H_0$
on $Z=S^3$ and write $\widetilde{\mathcal H}_a$ for its
pullback to $W_a$. For any geometric comparison
$u:W_a\to W_{a'}$ write
\[
 \mathfrak d(u)=
 \frac{\widetilde{\mathcal H}_a^{\,5}\cdot
 u^*\widetilde{\mathcal H}_{a'}-\mathcal H^6}
 {30\cdot 12^2\cdot 8}.
\]
Here $\mathcal H^6$ denotes its degree on $Z$. This uses
geometric markings on the untwisted varieties. The maps may
be required to respect a specified descent.

\begin{proposition}\label{sumcost}
In terms of the recovered factor maps $f_i$ one has
\[
 \mathfrak d(u)=\sum_{i=1}^3 d(f_i).
\]
\end{proposition}
\begin{proof}
The projection formula for the blowdown reduces the calculation
to $Z$. The permutation has no effect on the sum of factor
classes. The three terms in which $u^*\mathcal H$ contributes
from factor $i$ have degrees
\[
 \frac{5!}{1!\,2!\,2!}\,(H_0\cdot f_i^*H_0)
                   (H_0^2)^2=30\cdot 12^2 (H_0\cdot f_i^*H_0).
\]
Taking $u$ equal to the identity gives the same formula for
$\mathcal H^6$ with each mixed degree replaced by $12$.
Subtract and divide by the indicated constant.
\end{proof}

\section{An exact minimum over a comparison field}
Let $K$ have characteristic zero, and take a triple $\xi$ as
in Chapter~\ref{sec:field}. Let $b$ be the number of indices
with trivial character on $\Gamma_K$. It is $0,1$ or $3$.
For $b>0$ and $N\in\Z$ write $|N|=bq+r$ with $0\le r<b$,
and put
\[
 M_b(N)=(b-r)q^2+r(q+1)^2 .
\]
This is the least possible sum of squares of $b$ integers
with sum $N$. Indeed replacing two entries differing by at
least two by entries one step closer decreases the sum of
squares. At termination all entries differ by at most one,
equivalent to the displayed formula up to overall sign.

\begin{theorem}\label{mindegree}
If $b>0$, among all $K$-isomorphisms
\[
 X(a,\xi)\ \longrightarrow\ X(2^N a,\xi)
\]
the minimum of $\mathfrak d$, computed in the specified
geometric identifications, is $4M_b(N)$. The minimum of the
sum of word lengths of the recovered factor maps is $2|N|$.
If $b=0$ and $N\ne0$ there are no isomorphisms.
\end{theorem}
\begin{proof}
Equation~\eqref{desc} and rationality of the factors give
$\nu(f_i)=0$ on every active coordinate, with
$\sum_i\nu(f_i)=N$ by the centre equation. The bounds follow
from Lemma~\ref{cost}, Proposition~\ref{sumcost} and the integer
minimization. For equality use $h^{n_i}$ on the $b$ free factors,
with the exponents attaining the integer minimum, and use the
identity elsewhere. These exponents have the same weak sign,
so the same map attains the length bound. In rank two over $K$
apply Proposition~\ref{fieldtest}.
\end{proof}

For example an isomorphism from the reference to the fibre at
$2^5$ over a partially split field costs at least 100 in this
normalization. Over a fully split field the exponents $(2,2,1)$
cost 36, the exact minimum. Over the rational field there is
no comparison for the original triple. At a finite prime of
$\Q$ away from $2,13,17$ both local costs occur in infinite
sets of primes, since the splitting field is biquadratic.
Chebotarev gives densities $1/4$ for the cost 36 and $3/4$ for
the cost 100.

\section{A descended nef class}
The previous cost uses the coordinate sum $H_0$ after untwisting.
There is also a natural class over the ground field. Take
$L_0'=H_2+H_3$, the pullback of $\mathcal O(1,1)$ from the
base of the double projection for $j$. The projection is
invariant under $j$, and thus defined on every twist of the
factor. In particular this line bundle descends with no choice.
Write
\[
 e(g)=L_0'\cdot g^*L_0'-4 .
\]
This quantity is unchanged by multiplication on either side
by $j$. On $A$ it obeys a convenient two-sided estimate for
the least cost at fixed exponent.

\begin{proposition}
For every integer $s$ one has
\[
 8s^2\ \le\ \min_{\nu(g)=s} e(g)\ \le\ 32s^2 .
\]
\end{proposition}
\begin{proof}
Delete initial and terminal $j$ letters in a reduced expression,
which leaves $e$ and $\nu$ unchanged. An empty word satisfies
the assertion for $s=0$. Otherwise the pullback starts and ends
with reflection 2 or 3. Begin this time at $(0,1,1)$.
After the first reflection the two positive entries are 2 and
3, and the negative entry is $-1$. The same induction as in
Lemma~\ref{cost} with increments one gives $m_i\ge i$ and
positive entries at least $m_i+1$ after step $i$. Hence the
final coefficient sum is at least $2+l(l+1)$ for the resulting
length $l$, and the first coordinate $v_1$ is positive.
Pairing with $L_0'$ gives twice the sum plus twice $v_1$.
Consequently
\[
 e(g)\ge2l(l+1)\ge 8s^2.
\]
For the upper bound take $h^s$. Its alternating word has
length $l=2|s|$ and never reflects the first coordinate.
At each step $m_i=2i-1$ by induction on the other two
coordinates. The first coordinate becomes $2l^2$ and the
sum $2+2l^2$. Hence $e(h^s)=8l^2=32s^2$.
\end{proof}

Taking the sum of these descended classes and applying the
same product intersection calculation gives quadratic growth
of the least available comparison cost even with descent
built into the measuring classes. They are big and nef and
contract the exceptional loci. They do not polarize the
sixfolds. The growth nevertheless gives an obstruction for
very ample degrees as well.

\section{An ample degree bound}
For definiteness fix a projective embedding of the family
of twisted varieties over the parameter torus. Denote the
relative hyperplane bundle by $\mathcal A$ and the sum of the
descended nef classes on the blowup by $\mathcal L$.
For some integer $c>0$ the bundle $c\mathcal A-\mathcal L$
is relatively ample. By restriction it is nef on every fibre.
Multilinearity and nonnegativity of intersections of nef classes
on a projective variety give, for any comparison $u$,
\[
 c^6\,(\mathcal A_a^5\cdot u^*\mathcal A_{a'})
 \ \ge\ \mathcal L_a^5\cdot u^*\mathcal L_{a'} .
\]
The right side is at least
\[
 \mathcal L_a^6+30\cdot 4^2\cdot 8 M_b(N)
\]
for $a'=2^Na$ and $b>0$, by the last proposition. The degree of
the graph of $u$ for the Segre embedding is
$(\mathcal A_a+u^*\mathcal A_{a'})^6$, which includes six
times the mixed intersection on the left before the factor $c^6$.
Thus the least graph degree is unbounded with $|N|$ even at
one fixed place, although the variety degrees and Hilbert
polynomials are identical. Bounding the varieties permits a
phenomenon which a bound on comparison graphs would prevent in
this family.

\chapter{Rational curves and points on all twists}
\label{sec:density}

The common rational point in Theorem~\ref{main} comes from a
fixed point of the deck involution. For the rank-four equation
we can prove considerably more. The choice of the cubic and
higher terms happens to produce a useful curve on every
quadratic twist. This section only uses the equation, the
smoothness assertions and the geometry of a genus-one pencil.

\begin{theorem}\label{dense}
Let $k$ be any field of characteristic zero. For the surface
\eqref{four} and any $d\in k^\times$, the twist $S^{(d)}$ by
$j$ for $k(\sqrt d)/k$ contains infinitely many distinct curves
dominated by $\PP^1_k$. Their $k$-points are Zariski dense on
the surface. In particular for every $a$ and every triple
$\xi$ over $k$ the $k$-points on $X(a,\xi)$ are Zariski dense.
\end{theorem}

\section{A double multisection}
Use the projection to $y$ on $S$, invariant under $j$.
The word multisection means here a curve that maps
surjectively and generically finitely to the base. At $z=0$
our equation restricts to
\[
 (1+y)x^2+y^2=0.
\]
The two points in the generic $y$-fibre on this curve are
exchanged by $j$, which acts there by $x\mapsto-x$. On the
twisted curve write $x=\sqrt d\,x'$. The equation over $k$ is
$d(1+y)(x')^2+y^2=0$. Taking $u=y/x'$ gives a parametrization
\begin{equation}\label{multisection}
 y=-1-u^2/d,\qquad x'=y/u,\qquad z=0 .
\end{equation}
This is a rational map over $k$ into the twist since conjugation
of the square root agrees with $j$ on the curve. It extends
from its domain to $\PP^1_u$ by properness of the smooth
resolution. The resulting cover of the $y$-line has degree
two and is ramified at $u=0$, above $y=-1$. We need this
ramification to occur above a smooth fibre.

\begin{lemma}
The geometric fibre of $S^{(d)}\to\PP^1_y$ at $y=-1$ is a
smooth geometrically integral genus-one curve. The two maps
given by $u$ and $-u$ in \eqref{multisection} meet at the same
point of this fibre when $u=0$.
\end{lemma}
\begin{proof}
The fibre misses the node. Work over an algebraic closure so
the twist can be removed. The equation in $x,z$ becomes
\[
 x^2 z(1+z)+1-3z+3z^2=0.
\]
The two binary quadratics in $z$ multiplying $x^2$ and $1$
have disjoint simple zero sets. Indeed the second has
discriminant $-3$ and is nonzero at $0,-1$, and neither has
a root at infinity. Each zero is a simple branch point of the
degree-two map to the $z$-line. Locally this is verified by
differentiating in $z$ in the chart of $x$ or $1/x$ containing
the point. Elsewhere the two roots in $x$ are distinct. The
function defining the square root has odd order at a branch
point, so cannot be a square in the rational function field.
This proves smoothness and geometric integrality, and the four
simple branch points give genus one by Riemann--Hurwitz.
The limit at $u=0$ in \eqref{multisection} has $z=0$ and
$x=\infty$, independent of the choice of sign.
\end{proof}

\section{A nontorsion section without a height calculation}
We record precisely the general observation used here.

\begin{lemma}\label{meeting}
Let $\mathcal C\to U$ be a smooth proper family of geometrically
integral genus-one curves over a connected smooth curve in
characteristic zero. Let $P,Q$ be sections which meet in one
geometric fibre but are different generically. With $P$ as zero
section, $Q$ has infinite order on the generic elliptic curve.
\end{lemma}
\begin{proof}
A smooth proper genus-one curve with section carries its
elliptic curve structure, given by the identification with the
relative degree-zero Picard scheme via $R\mapsto[R-P]$. If
$[m]Q=P$ generically for a positive integer $m$, the equality
extends by separatedness. Then $P,Q$ are two sections of the
finite \'etale scheme of $m$-torsion, since $m$ is invertible.
The equalizer of sections of a separated \'etale morphism is
both open and closed, by the diagonal criterion. It is nonempty
by hypothesis and hence the whole of $U$. This contradicts
generic distinctness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dense}]
Take a Zariski open neighbourhood of $-1$ in the base on which
the pencil is a smooth proper family of geometrically integral
genus-one curves. Such an open exists by the preceding smooth
fibre, flatness of the pencil over the smooth base curve and
openness of geometric integrality here. Pull it back by
$u\mapsto-1-u^2/d$. The resulting open $U\subset\PP^1_u$ is
connected and contains zero. The two maps \eqref{multisection}
and its conjugate under $u\mapsto-u$ are sections $P,Q$ of
this pullback. Their points differ generically by the opposite
values of $x'$. Lemma~\ref{meeting} gives infinitely many
distinct sections $[m]Q$ with origin $P$.

The morphism from the pulled-back surface to the original
surface over this open of the $y$-line is finite of degree two.
Each section maps to a curve dominating that open. Only
finitely many sections can have the same image, since the
inverse image of its generic point under a finite map is
finite and a section is determined by its generic point.
Consequently the closures of the images in $S^{(d)}$ give
infinitely many distinct curves dominated by $\PP^1_k$.
Each has a dense set of rational points since $k$ is infinite.
A proper closed subset of an integral surface has only finitely
many curve components. This proves density.

The three twisted factors in the product defining $X(a,\xi)$
are surfaces of the stated form. Products of dense sets of
rational points are dense, for example by restricting successively
to the slices through those points. Intersect with the open
complement of $D^3$, where all the blowdowns are isomorphisms.
This proves density on the sixfolds.
\end{proof}

\section{A common source of dense points}
There is a uniform statement underlying this proof. For a
fixed triple of characters choose one $d_i$ representing each
square class. The three curves with parameters $u_i$ and
formula \eqref{multisection} are independent of the centre
parameter $a$. So are their multiples under the relative group
law, computed after the three base changes. Consequently one
can choose a countable collection of rational maps from
$(\PP^1)^3$ into the twisted product, all defined over the
ground field, whose images jointly have dense rational points.
Discard the finitely many curves contained in the marked $D$
in each factor and restrict the maps to the inverse image of
the common dense open. The maps now supply the same rational
points in every companion of the rank-four example.

For comparison, no single such map can be dominant on a
sixfold, by dimension. Even a rational map from six-dimensional
projective space cannot dominate in characteristic zero.
Indeed a dominant map of equal dimension is generically
separable and pulls back a nonzero global top form to a
nonzero rational top form. The pullback extends regularly
across the domain of indeterminacy by properness and extension
in codimension two, while projective space has no nonzero
regular top forms. The family of curves proves density without
a unirationality conclusion.

\chapter{The moving surface and invariants of the blowups}
\label{sec:invariants}

Fix a ground field $k$ of characteristic zero and an ordered
triple $\xi$ as in Chapter~\ref{sec:field}. In this chapter
either of our two explicit surfaces can be used. Write $Z_\xi$
for the twisted product of the three surfaces and $C_\xi$ for
its twisted copy of $D^3$. In these terms the sixfold is the
blowup of $Z_\xi$ at a fixed point and a surface $B_{a,\xi}$
inside $C_\xi$. We describe that surface over $k$, compute
additive invariants, and show that even the graded Chow rings
agree for all nonzero parameters. For Chow groups and the
intersection formulas we use \cite{Fulton}.

\section{The moving centre is split}
Choose square roots $\rho_i$ in $\bar k$ realizing the three
characters. Thus $\gamma(\rho_i)=(-1)^{\xi_i(\gamma)}\rho_i$,
with $\rho_i=1$ possible for a trivial character. Since
$\sum\xi_i=0$, the product $\rho=\rho_1\rho_2\rho_3$ belongs to
$k^\times$. The change $t_i=\rho_i s_i$ gives coordinates over
$k$ on $C_\xi\simeq(\PP^1)^3$. It fixes the point of the first
centre and turns the torus equation of the moving centre into
$s_1s_2s_3=a/\rho$. Scaling $s_3$ now identifies every centre
with the same split surface over $k$.

\begin{lemma}\label{toric}
Let $B$ be the closure of $s_1s_2s_3=1$ in $(\PP^1)^3$.
Projection to $(s_1,s_2)$ identifies it with
\[
 \Bl_{\{(0,\infty),(\infty,0)\}}(\PP^1\times\PP^1).
\]
Its anticanonical bundle is the restriction of
$\mathcal O(1,1,1)$ and has self-intersection six.
\end{lemma}
\begin{proof}
Write $s_i=u_i/v_i$. The rational third coordinate over the
first two is $(v_1v_2:u_1u_2)$, whose ideal of indeterminacy
is generated by these two sections of $\mathcal O(1,1)$.
Their common scheme is exactly the two displayed reduced
points. Near either point the generators are parameters up
to units, so the closure of the graph is the blowup of the
ideal. The graph is dense in our smooth surface, proving the
identification. The adjunction formula for the divisor of
multidegree $(1,1,1)$ gives the anticanonical bundle. Writing
$x_i$ for the three ruling pullbacks on the ambient product
gives $(x_1+x_2+x_3)^3=6$ since each $x_i^2$ is zero.
\end{proof}

In particular all centres are split del Pezzo surfaces of degree
six. The way they sit in the product carries the parameter.
For example scaling $s_3$ by $a'/a$ matches them \emph{inside}
$C_\xi$ for every $a,a'$. Extending such a comparison to a
product automorphism satisfying the Galois conditions is what
the isomorphism problem tests.

\section{Classes of varieties and point counts}
In the Grothendieck ring of varieties over $k$, write
$\mathbb L=[\mathbb A^1]$. The defining relation expresses
the class of a variety as the sum of the classes of a closed
subset and its complement. Projective bundles have class
the product with the class of their fibre by stratification
into trivializing pieces. Hence
\[
 [B]=1+4\mathbb L+\mathbb L^2 .
\]
Blowing up a smooth centre of codimension $c$ replaces it by
a projective bundle of fibre $\PP^{c-1}$. Therefore
\begin{align}
 [X(a,\xi)]={}&[Z_\xi]+\sum_{i=1}^{5}\mathbb L^i
 \nonumber\\
 &+(\mathbb L+\mathbb L^2+\mathbb L^3)
                 (1+4\mathbb L+\mathbb L^2).
 \label{groth}
\end{align}
The equality holds for all $a$, including pairs lying in
different geometric isomorphism classes. In particular it
gives a direct reason for equality in any additive realization
of this ring.

The same argument works for reductions where the centres and
product are smooth, $a$ is a unit, and our split coordinates
on $C_\xi$ extend. These requirements exclude a finite set
for any given list of parameters and can be made uniform on
the family of parameters $2^n$. Over a finite residue field
of cardinality $q_0$ at such a place, for every extension of
degree $r$ write $Q=q_0^r$. The numbers of points satisfy
\begin{align*}
 \# X(a,\xi)(\F_Q)
   ={}&\# Z_\xi(\F_Q)+\sum_{i=1}^5Q^i\\
      &+(Q+Q^2+Q^3)(1+4Q+Q^2).
\end{align*}
Here varieties in the formula denote their reductions. In
particular their local zeta functions, defined by the
exponential of $\sum_{r\ge1}\#X(\F_{q_0^r})T^r/r$, are
independent of $a$ at these places. More explicitly the factor
multiplying the zeta function of $Z_\xi$ is
\[
 \prod_{i=1}^5 (1-q_0^iT)^{-b_i},
 \qquad (b_1,b_2,b_3,b_4,b_5)=(2,6,7,6,2).
\]
These exponents come from the last two terms of
\eqref{groth}. Equality of counts here does not require any
comparison of the embeddings of the two surfaces in $Z_\xi$.

\section{Cohomology groups}
For a smooth centre $Y$ of codimension $c$ in a smooth
projective variety $Z$, the cohomology of the blowup in degree
$m$ has the additive decomposition
\begin{equation}\label{coh}
 H^m(Z)\ \oplus\ \bigoplus_{i=1}^{c-1} H^{m-2i}(Y)(-i).
\end{equation}
In \'etale cohomology use rational $\ell$-adic coefficients
on the geometric varieties with their Galois actions. Over
$\C$ the same decomposition holds for rational Hodge
structures. In either case the maps are pullback from $Z$ and
Gysin pushforward from the exceptional divisor of the classes
pulled back from $Y$ times the $(i-1)$-st power of its
relative hyperplane class. To recall the argument, the
projective bundle formula decomposes the cohomology of the
exceptional divisor into powers $0,\ldots,c-1$. Restricting
each exceptional summand back to that divisor multiplies by
minus its hyperplane class by self-intersection. This accounts
for every positive power, independently of classes pulled
back from $Z$. The long exact sequences for the two pairs
with the same open complement identify the remaining quotient
with $H^m(Z)$. Equivalently the pullback from $Z$ is split by
proper pushforward, and restriction identifies its complement
with the positive powers just described.

The formula for $B$ in Lemma~\ref{toric} shows that its
cohomology is pure Tate, with multiplicities $1,4,1$ in even
degrees $0,2,4$. Formula~\eqref{coh} therefore gives identical
Galois representations for each fixed $\xi$ in each degree.
The additive contribution above the product in degree $2i$
is $b_i$ copies of the $i$-th Tate class, with the same
$b_i$ as above. The product of K3 surfaces has no odd
cohomology, and each centre has none, so this vanishing
persists upstairs.

For the complex Betti numbers use $s$ to record a degree of
two. The polynomial of the sixfold is
\begin{align*}
 &(1+22s+s^2)^3+\sum_{i=1}^5 b_i s^i\\
 &\quad=1+68s+1461s^2+10787s^3\\
 &\hspace{34mm}{}+1461s^4+68s^5+s^6 .
\end{align*}
The Euler characteristic is $13847$. As a check, the product
has Euler characteristic $24^3=13824$, and the exceptional
contributions are $5$ and $3\cdot6$. This calculation does
not detect the index of a companion. Also, since the family
over $\C^\times$ is proper and smooth, the complex manifolds
are diffeomorphic by smooth local triviality along paths.

\section{The ring structure of the Chow groups}
Write $\operatorname{CH}^*$ for the graded Chow ring with
integer coefficients. We show a stronger invariance than the
additive formulas. The argument is included to indicate which
parts of the geometry of the centres the ring remembers.

\begin{lemma}\label{ringblow}
For a regular embedding $i:Y\hookrightarrow Z$ of smooth
projective varieties of codimension $c\ge2$, the graded Chow
ring of $\Bl_Y Z$ is determined by the following data.
\begin{enumerate}
\item The graded Chow rings of $Z$ and $Y$.
\item The pullback $i^*$ and pushforward $i_*$.
\item The Chern classes of the normal bundle $N$ of $i$.
\end{enumerate}
The determination is compatible with pullback of classes from
$Z$ and with the exceptional divisor class.
\end{lemma}
\begin{proof}
Let $p$ denote the blowdown, and $j:E\hookrightarrow\Bl_Y Z$,
$\pi:E\to Y$ the exceptional inclusion and projection. Here
$E$ parametrizes lines in $N$ with tautological subbundle
$\mathcal O_E(-1)$, and $z=c_1(\mathcal O_E(1))$. The additive
blowup formula \cite[Proposition 6.7]{Fulton} gives unique
expressions as sums of
\[
 p^*\alpha,\qquad j_*(z^{l-1}\pi^*\beta_l),
       \qquad 1\le l\le c-1 .
\]
The projection formula computes products with $p^*\alpha$
using $i^*\alpha$. Self-intersection gives
\[
 j_*v\cdot j_*w=j_*(-zvw).
\]
The projective bundle relation on $E$ is
$z^c+\pi^*c_1(N)z^{c-1}+\cdots+\pi^*c_c(N)=0$. Thus only
$j_*(z^{c-1}\pi^*\beta)$ still needs reduction. The excess
intersection formula gives
\[
 p^*i_*\beta
  =j_*\left(\pi^*\beta
    \sum_{t=0}^{c-1} z^{c-1-t}\pi^*c_t(N)\right)
\]
because the excess bundle is $\pi^*N/\mathcal O_E(-1)$.
The highest term has coefficient one. This reduces it using
only the listed data, as required.
\end{proof}

\begin{theorem}\label{chow}
For a fixed triple $\xi$ and any $a,a'\in k^\times$, there
is an isomorphism of integral graded rings
\[
 \operatorname{CH}^*(X(a,\xi))
   \ \simeq\ \operatorname{CH}^*(X(a',\xi)).
\]
It identifies the pullbacks from the common product and the
two exceptional divisor classes. The construction is compatible
with extension of the ground field.
\end{theorem}
\begin{proof}
Use the same abstract $B$ for both moving centres. Their maps
to $Z_\xi$ have the form
$i_a=i_C\circ m_a\circ i_B$, with $i_C:C_\xi\to Z_\xi$ the
fixed inclusion, $i_B$ the embedding of $B$ for product
parameter one in the split coordinates, and $m_a$ a scaling
of the third split coordinate by $a/\rho$. The automorphism
$m_a$ acts trivially by pullback and pushforward on the
integral Chow ring of $(\PP^1)^3$, since the ring is generated
by its ruling classes. Thus $i_a^*$ and $(i_a)_*$ are
independent of $a$. The normal Chern classes are independent
as well, by
\[
 c(N_{i_a})=i_a^*c(TZ_\xi)/c(TB).
\]
For the point centre everything is fixed. The two exceptional
divisors are disjoint, so mixed products of their supported
classes vanish. Apply Lemma~\ref{ringblow} to the two centres,
or equivalently take its decomposition separately on both
disjoint components. The formulas give the stated isomorphism
by identifying summands. All maps in the construction commute
with field extension.
\end{proof}

In particular the canonical classes correspond under this
isomorphism. Indeed the blowup formula for the canonical divisor
adds $5$ times the exceptional divisor over the point and $3$
times that over the surface to the pullback from the product.
The ring isomorphism also preserves degree on zero-cycles,
by pushing down to the common product. All the integer-indexed
sixfolds are geometrically isomorphic. For distinct integer
indices, Theorem~\ref{exact} rules out an isomorphism over every
characteristic-zero field in which none of $13,17,221$ is a
square. The use of actual
automorphisms on the product in Chapter~\ref{sec:recovery}
is essential to that distinction.

For the rank-four model the divisor ranks can be read off
explicitly. On each geometric factor the rank is four.
An active character leaves the three-dimensional span of
$H_2,H_3,D$ fixed and an inactive one leaves all four
directions fixed. The fixed classes just listed have rational
representatives, by the projection to the $(y,z)$ base and
the descended exceptional curve. The inactive factors
retain also $H_1$. There are no mixed Picard terms since
the factors have trivial Picard varieties. Both blowup
centres are geometrically integral and defined over $k$,
so the two exceptional divisors supply two further rational
classes. Consequently the sixfold has geometric Picard
number $14$ and rational divisor rank $11+b$ with $b$ the
number of inactive coordinates. This provides another way
of detecting a change of field, though it still does not
distinguish integer indices over the same field.

\chapter{Forcing the coordinate lattice with a projective bundle}
\label{sec:bundle}

There is a second way to obtain an exact integer classification
if one allows a larger dimension. It combines the one-node
construction with the use of an auxiliary vector bundle in
\cite{MP}. Its purpose is to isolate what the Picard calculation
contributes. The entire argument in this and the next chapter
uses \eqref{explicit}, independently of Lemma~\ref{rank} and
its finite computation. In particular, it gives no additional
claim about the unknown multiplier group of the sixfold of
\eqref{explicit} itself.

Keep the original notation $S,D,H_i$ for \eqref{explicit}.
Let $M=\sum_i\Z H_i$. We will recover $M_\Q$ as an invariant of
the projective bundle. The relevant marked group is
\[
 A_M=\{g\in A:g^*M_\Q=M_\Q\}.
\]

\section{Eliminating ambient symmetries}
\begin{lemma}\label{nosymm}
No nonidentity symmetry by projective changes of the three
coordinates and a permutation preserves \eqref{explicit}.
Consequently
\[
 \{g\in\Aut(S,D):g^*M_\Q=M_\Q\}
    =\langle\tau_1,\tau_2,\tau_3\rangle\simeq C_2*C_2*C_2 ,
\]
and $A_M\simeq C_2*C_2*\Z$ with the generators and multipliers
of Proposition~\ref{allA}.
\end{lemma}
\begin{proof}
A symmetry fixes $O$ and preserves $q$ up to a scalar. It
therefore fixes the direction $x$, since only $y,z$ appear
in a mixed term in $q$. Clear the denominators as in
Proposition~\ref{allA}, calling them $1+ux,1+vy,1+wz$ in
source order. Divide the entire transformed equation by
the scalar of the quadratic term. Contributions to the
cubic coefficients from clearing denominators in $q$ are
as follows.
\[
\begin{array}{c|cccc}
 \text{monomial} & xy^2 & xz^2 & xyz & x^2y\\ \hline
 \text{coefficient} & 2u & 4u & 6u & 2v\\
\end{array}
\]
For $x^2z,y^2z,yz^2$ the corresponding entries are
$2w,2w+3v,4v+3w$.

In the diagonal case write the three linear numerators as
$\alpha x,\beta y,\beta z$ with $\alpha^2=\beta^2$. The
coefficient of $xy^2$ gives $2u=0$. The coefficient of
$xz^2$ then gives $b\alpha=b$, so $\alpha=1$. The coefficients
of $x^2z,yz^2$ imply $2w=4v+3w=0$. Finally the coefficient
of $x^2y$ gives $b\beta=b$. Thus the transformation is the
identity.

In the exchange case the numerators are
$\alpha x,2c z,c y$ with $\alpha^2=2c^2$, by $q$. The
original $b z^2x$ contributes $b\alpha/2$ at $xy^2$ and
zero at $xz^2$. Hence
\[
 2u+b\alpha/2=0,\qquad 4u=b,
\]
so $\alpha=-1$. The coefficient of $xyz$ requires
$6u+b\alpha/11=b/11$, or $u=b/33$, inconsistent with
$u=b/4$. This excludes exchange.

The lattice $M$ is saturated by the determinant and
primitivity argument of Proposition~\ref{allA}, which used
no rank assumption for that step. For the subgroup preserving
$M_\Q$ the reduction on the coefficient sum of $g^*H_0$
therefore applies verbatim. It reduces to a permutation of
the complete pencils, hence to the ambient symmetries just
excluded. Freeness and the description of the marked subgroup
use only the three reflection matrices and their restrictions
to $D$, which are the same for both surfaces.
\end{proof}

\section{A finite set of line bundles}
Write $\mathcal U=M^\perp$ in the integral geometric Picard
group of $S$. This lattice contains $D$. Since $H_0^2=12>0$,
the Hodge index theorem makes $\mathcal U$ negative definite.
Its integral isometry group is finite, because each vector of
a chosen basis must have its image among the finitely many
lattice vectors of the same length for the negative of the
form. By \eqref{reflection} the deck group preserves $M$, as
does the Galois group, which fixes its basis. Thus the group
they generate acts on $\mathcal U$ through a finite group.

Take the union $\mathcal T$ of the orbits of an integral basis
of $\mathcal U$ under this action. This is a finite set of
nonzero classes, spanning $\mathcal U$ and permuted by the
deck and Galois actions. Choose a finite Galois field $K_0/\Q$
over which a representative line bundle $L_t$ for each
$t\in\mathcal T$ is defined. Write $p:S_{K_0}\to S$ and put
\[
 \mathcal F_0=\bigoplus_{t\in\mathcal T} p_*L_t,\qquad
 \mathcal F=\mathcal F_0\oplus j^*\mathcal F_0 .
\]
Pushforward along $p$ is locally free on these bundles by
finite \'etale base change. Geometrically each selected class
occurs in $\mathcal F_0$ with multiplicity $[K_0:\Q]$.
For a deck word $g$, the bundles $g^*L_t$ and $L_{g^*t}$ are
isomorphic over $K_0$. Indeed their quotient is geometrically
trivial, so by base change of sections it has a nonzero section
which becomes a nowhere vanishing constant geometrically.
Consequently $g^*\mathcal F_0\simeq\mathcal F_0$ over $\Q$
by pushforward. The same is true for $\mathcal F$ since
$jg$ is a deck word. No compatibility between all such
isomorphisms is required.

For $j$ one does need a lift of order two to define twists.
The exchange of the two summands canonically identifies
$j^*\mathcal F$ with $\mathcal F$ and its square is the identity.
This explains the extra direct summand. On $Z=S^3$ form
\[
 \mathcal E=\mathcal O_Z\ \oplus\
      \bigoplus_{i=1}^3\operatorname{pr}_i^*\mathcal F .
\]
Use the same symbol for the pullback to $W_a$. The three
individual $j$ actions lift to commuting involutions on this
bundle over the product, preserving the unique distinguished
trivial summand. The even sign actions lift on the blowup
family. Permuting the three factors also permutes the three
copies of $\mathcal F$ canonically.

Let $P_a=\PP_{W_a}(\mathcal E)$ with the convention of
one-dimensional quotients. These varieties form a projective
bundle over the entire blowup family before twisting. For
characters $\xi$ of zero sum the above linearizations give a
descended vector bundle $\mathcal E_\xi$ on $X(a,\xi)$, now
using the sixfold from \eqref{explicit}. Denote the resulting
projectivization by $V(a,\xi)$. It is smooth and projective
with a rational section over its base from the distinguished
quotient. The rank of the auxiliary bundle is fixed for the
whole family, although we do not compute the minimal rank
required by this method.

\section{Recovering the projective bundle map intrinsically}
An isomorphism of projective bundles as abstract varieties
need not be given together with any information on the
projections. We first recover those projections.

\begin{lemma}\label{bundlemap}
Every geometric isomorphism $P_a\to P_{a'}$ descends uniquely
to an isomorphism $W_a\to W_{a'}$. This operation is compatible
with composition and field conjugation.
\end{lemma}
\begin{proof}
The global six-forms on $W_a$ form a line. Indeed the volume
form on $S^3$ pulls back to a nonzero form, and any other form
extends from the complement of the two centres to the product.
For $\pi:P_a\to W_a$, all global six-forms on $P_a$ are pullbacks
of these. On a trivializing open, decompose the differential
forms on the product with projective space. Every component
of positive degree along the fibre vanishes by the vanishing
of global positive-degree forms on projective space. Functions
along the projective fibre are constant, giving the assertion
on each open and hence globally.

At a general point of $P_a$ the kernel of a generator of this
line is exactly the vertical tangent space. An abstract
isomorphism $u$ preserves these kernels. Thus $\pi' u$ has
zero differential along the generic fibre of $\pi$. By the
function-field argument of Lemma~\ref{product}, $\pi' u$
factors through a rational map $f:W_a\dashrightarrow W_{a'}$.
On the inverse image of an open where $f$ is regular, equality
with $f\pi$ holds everywhere by separatedness. For any open
trivialization of $\pi$ choose a regular section and compose
with $\pi'u$. This gives a regular extension of $f$ on that
open, since the section also agrees with the factorization
over its dense intersection with the regular locus. The
extensions agree on overlaps. The inverse is obtained by
applying the same argument to $u^{-1}$. Uniqueness of descent
gives the two compatibilities.
\end{proof}

\begin{proposition}\label{bundleimage}
The image of the geometric isomorphisms $P_a\to P_{a'}$ on
the base is exactly
\[
 \{p\in A_M^3\rtimes\mathfrak S_3:\mu(p)=a'/a\}.
\]
Each such base isomorphism for rational parameters has a lift
defined over $\Q$.
\end{proposition}
\begin{proof}
For the recovered $f$ an isomorphism of the projectivizations
gives $f^*\mathcal E\simeq\mathcal E\otimes L$ for a line
bundle $L$ on $W_a$. Indeed the pullback of the relative
hyperplane bundle has fibre degree one, since a projective
space isomorphism preserves that degree. The projective
bundle formula for Picard groups gives the possible twist by
a pullback from the base, and pushforward gives the assertion.

Over an algebraically closed field the multiset of line bundle
summands of such a split bundle is intrinsic. To see this,
compose an isomorphism and its inverse on one summand of the
source. The identity is a sum of endomorphisms factoring
through the individual target lines. These endomorphisms
are scalars, as the base is proper and geometrically integral.
A nonzero term must be an isomorphism to that intermediate
line and back. Using this invertible diagonal block, elementary
row and column operations clear its row and column, and
induction gives the assertion with multiplicities.

The rational span of differences of the classes of the
summands is unchanged by the common twist. In the present
bundle the trivial summand shows that this span is exactly
the sum of the three pulled-back spaces $\mathcal U_\Q$.
It is a direct sum since the three factor Picard groups are
independent by restriction on slices of the product, and
pullback through blowup is injective. By
Proposition~\ref{isos} the base map acts by factor maps and a
permutation. Intersecting the recovered span with each
individual factor Picard space recovers its own
$\mathcal U_\Q$. Taking orthogonal complements in that factor
recovers $M_\Q$. Thus every recovered $f_i$ lies in $A_M$.

Conversely the deck invariance of $\mathcal F$, together with
the permutation of summands, gives bundle isomorphisms
covering all displayed base maps. The isomorphisms for
individual deck words were constructed over $\Q$, proving
the final assertion.
\end{proof}

\chapter{Vertical automorphisms and descent of the bundle}
\label{sec:vertical}

The recovered action of the previous chapter controls the base
of every comparison. We must still account for possible twists
which do nothing to that base. This issue arises even for
projective space, where a nontrivial Brauer class can obstruct
a vector-space description. In our setting one distinguished
summand gives a direct normalization of the lifting matrices.

\section{A splitting criterion}
Let $W$ be a smooth projective geometrically integral variety
over an infinite field $k$ of characteristic zero. Suppose
$\Pic(W_{\bar k})$ is torsion-free. Let $\mathcal E'$ be a
vector bundle on $W$ with a fixed direct sum decomposition
over $k$,
\[
 \mathcal E'=\mathcal O_W\oplus\mathcal F' ,
\]
where geometrically $\mathcal F'$ is a sum of nontrivial
line bundles. We do not require them to be distinct. Write
$\mathcal A=H^0(W,\operatorname{End}\mathcal E')$, a
finite-dimensional associative algebra over $k$ with identity.
Use $\mathcal A_{\bar k}$ for scalar extension, which computes
the same algebra of sections after geometric base change.

\begin{lemma}\label{vertical}
The group $N$ of geometric automorphisms of
$\PP_W(\mathcal E')$ over $W_{\bar k}$ is the quotient
$\mathcal A_{\bar k}^{\times}/\bar k^\times$. The central
quotient admits a Galois-equivariant group section, and
\[
 H^1(\Gamma_k,N)=1
\]
for continuous cocycles with discrete coefficients.
\end{lemma}
\begin{proof}
As in the projective bundle formula above, every such
automorphism comes from a bundle isomorphism up to twist by a
line bundle. Taking determinants gives $L^{\otimes r}$ trivial
where $r=\operatorname{rk}(\mathcal E')$. The torsion-free
assumption forces $L$ trivial. The bundle automorphisms acting
trivially on the projective space bundle are fibrewise scalar,
hence given by a global unit and so scalar over $\bar k$. Use
the action of a bundle automorphism $g$ on a quotient $q$ by
$q\mapsto q g^{-1}$, so this indeed gives a group homomorphism
in the quotient convention.

Projection to the matrix entry on the distinguished trivial
line defines a $k$-linear map $\varepsilon:\mathcal A\to k$.
It is a unital algebra homomorphism. To verify multiplicativity
over $\bar k$, every cross term in this entry of a product
factors through a nontrivial line summand. A nonzero scalar
factorization of the identity of the trivial line through
another line makes both lines isomorphic, an impossibility.
Thus all cross terms vanish. Each unit has nonzero entry by
multiplicativity. Dividing a representative by this entry
defines the asserted section, since it is independent of
scalars and the original decomposition is defined over $k$.

Finally a cocycle in $N$ lifts via the section to a cocycle
$a_\gamma$ of units in $\mathcal A_{\bar k}$. The maps
$v\mapsto a_\gamma\,{}^\gamma v$ define a semilinear Galois
action on this vector space. It descends by ordinary linear
Galois descent, which can be applied over a finite Galois
extension containing all the data by continuity. Its invariant
vectors form a $k$-space whose scalar extension is the full
space. Some invariant vector is a unit. Indeed the determinant
of the operator of left multiplication is a nonzero polynomial
on the full space, since it is one at the identity. In coordinates
of an invariant basis a nonzero polynomial over $\bar k$ cannot
vanish on all tuples over the infinite field $k$. For an invariant
unit $v$ the identity
\[
 a_\gamma=v({}^\gamma v)^{-1}
\]
exhibits a coboundary. Projecting back to $N$ proves the claim.
\end{proof}

The distinguished summand occurs once, a fact used exactly
in the multiplicativity proof. For instance with two trivial
summands, matrices interchanging them have zero first
diagonal entry but invertible square. Thus that proof could
not be applied to an arbitrary direct sum of lines.

\section{Classifying all bundle companions}
For $W=X(a,\xi)$ the torsion-free hypothesis holds. Over
$\C$ the underlying blowup $W_a$ is simply connected and
has $H^1(W_a,\mathcal O)=0$ by Hodge theory. The exponential
sequence embeds the Picard group into $H^2(W_a,\Z)$, torsion-free
by the universal coefficient theorem and $H_1=0$. Alternatively
use the blowup Picard formula and the direct sum of factor
Picard groups for a product with trivial Picard varieties.
For a number field these arguments apply after embedding the
algebraic closure in $\C$, since pullback on Picard classes
is injective here. The descended bundle $\mathcal E_\xi$
has its fixed trivial summand and complementary sum. No other
geometric line summand is trivial, by the construction of
$\mathcal T$ and injectivity of pullback.

\begin{theorem}\label{bundlecomp}
For the projectivizations $V(a,\xi)$ over \eqref{explicit}
the field test of Proposition~\ref{fieldtest} and the full
companion classification of Theorem~\ref{weak} hold with
$V$ in place of $X$. In particular for $13,17,221$ over
$\Q$ the integer family is the entire companion set for
$V(1,\xi)$, with no Picard number certificate required.
\end{theorem}
\begin{proof}
The group of geometric automorphisms of $P_{a_0}$ maps
onto the rational discrete group
\[
 G_M=\ker(\mu:A_M^3\rtimes\mathfrak S_3\to\Q^\times)
\]
with kernel the vertical group. Each element has a rational
lift for $a_0\in\Q^\times$, and a $k$-lift for
$a_0\in k^\times$ by the same construction. This is surjectivity
on individual elements. We do not assume a group splitting
for the whole base action.

In comparing two prescribed twists the descended base map
must satisfy \eqref{desc} with entries in $A_M$. This gives
the necessity of the field test, since the calculations in
Proposition~\ref{allA} for $A$ hold for $A_M$ by
Lemma~\ref{nosymm}. For sufficiency reorder identical
characters using the canonical permutations of the summands.
A sign correction uses the specified lift of $j$ on one
summand, commuting with all the sign actions. An exponent
correction, when allowed, uses a bundle isomorphism over a
power of $h$ on an inactive coordinate, with the identity
on the other summands. It commutes with all active actions.
These are the equivariant lifts required for the field test.

Now take an arbitrary almost-everywhere companion of the
reference $V(a_0,\xi)$. Over $\bar k$ identify it with
$P_{a_0}$. Its cocycle projects functorially to a homomorphism
$\rho:\Gamma_k\to G_M$. Here the Galois action on the target
is trivial by rationality of the deck maps. The homomorphism
is continuous with finite image, since the chosen identification
is defined over a finite extension. Local isomorphisms give
conjugacy of this projected homomorphism to $J_\xi$ on local
subgroups outside the exceptional set. This step holds even
if the local vertical automorphisms have coefficients in the
algebraic closure of the completion, because the recovered
base maps still belong to the same rational group.

The proof of Theorem~\ref{weak} now yields a comparison
of the projected data with the prescribed switches at
$a'=a_0 2^n$. When $s(\xi)\le1$ take $n=0$. More explicitly,
the simultaneous conjugator in the larger product group
changes the parameter from $a_0$ to $a'$ by its multiplier,
where a possible sign is corrected by $j$. In the cyclic
case a conjugator in $G_M$ suffices. In all cases the
individual comparison of the untwisted projective bundles
lifts by Proposition~\ref{bundleimage}, over the ground field.
Transport the given descent datum by this lift. Its projection
is now exactly $J_\xi$ on $W_{a'}$.

Compare this transported datum with the fixed linearized
datum defining $V(a',\xi)$. Their difference is a cocycle
for the vertical automorphism group with the Galois action
twisted by the latter datum. Indeed, writing the two cocycles
as $b_\gamma,c_\gamma$, their quotient $b_\gamma c_\gamma^{-1}$
lies in the vertical group and satisfies the cocycle identity
for
\[
 n\longmapsto c_\gamma\,{}^\gamma n\,c_\gamma^{-1}.
\]
This is precisely the ordinary action for the vertical group
of the descended projectivization $\PP(\mathcal E_\xi)$,
because $c$ came from a linearization. Lemma~\ref{vertical}
kills this cocycle. Thus the arbitrary companion has one of
the claimed representatives. The already proved field test
decides the global equivalences and exactly the required local
ones. This proves the theorem.
\end{proof}

\section{Geometry of the bundle}
The projective bundle recovers the relevant coordinate
subspace independently of the rank of the ambient divisor
lattice. Its role is different from adding a polarization. It
admits the whole infinite deck subgroup acting on the base
through the allowed product multipliers. The vertical group
can have positive dimension. Its action does not alter the
classification in Theorem~\ref{bundlecomp}, but it does
change the geometry. For example the canonical bundle
restricts to a negative multiple of the hyperplane class
on each positive-dimensional projective fibre, so all
positive plurigenera vanish. This family has Kodaira
dimension $-\infty$.

The varieties are simply connected over $\C$, by the
homotopy sequence of the projective bundle over the simply
connected blowup. They have rational points by the descended
section and the point on the base. The blowups share the
same open off the marked product of three curves, and the
bundles there are pulled back from the same twisted product
with the same linearizations. Thus these projective bundles
also contain a common open over $k$. This gives an independent
exact example in higher dimension, with a transparent tradeoff
between geometry of the total space and the lattice information
needed on the surface.

The change in automorphisms is also visible over the
ground field. Multiplying the distinguished trivial summand
by an arbitrary scalar in $k^\times$ and fixing the
complement gives a subgroup isomorphic to $k^\times$ of
the vertical group. No nonidentity such element is scalar
on the full bundle because the complement has positive
rank. Thus the bundle example has infinitely many rational
automorphisms even in the rank-two character case, while
the corresponding reference sixfold of \eqref{explicit}
for $13,17,221$ has only four. Triviality of the cohomology
set in Lemma~\ref{vertical} is consistent with this large
group of rational points.

\chapter{Products and regrouping of quadratic characters}
\label{sec:products}

A single sixfold has exactly one character triple among its
companions. For a product the same determinant principle can
recover every individual character without determining how
they are grouped into triples. We classify this ambiguity for
a family of products. It produces companions that cannot be
obtained by independently replacing each factor with one of
its companions.

Throughout this chapter use the rank-four equation and a number
field $k$. Write addition of quadratic characters in $\F_2$.
For a two-dimensional subspace $U$ of the group of quadratic
characters of $\Gamma_k$, let $U^\circ$ denote its three nonzero
members. They have sum zero. Denote by $X(n,U)$ the variety
$X(2^n,\xi)$ for any ordering $\xi$ of $U^\circ$. The ordering
is immaterial up to rational isomorphism by
Proposition~\ref{fieldtest}.

\section{Every geometric comparison respects the blocks}
We first work geometrically with a product of $d\ge1$
blowups $W_{a_i}$ from a fixed surface as in
Chapter~\ref{sec:K3}. Call the three surface positions of
one blowup a block. The product has a blowdown to $S^{3d}$.

\begin{lemma}\label{blocks}
Every geometric isomorphism
\[
 \prod_{i=1}^d W_{a_i}\ \longrightarrow\
 \prod_{i=1}^d W_{a'_i}
\]
is a product of geometric isomorphisms of the factors followed
by a permutation of the blocks.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{product} applies to any number of K3
factors. For clarity, for a two-form $\sum c_i\omega_i$ its
square has coefficients $2c_ic_l$ in independent multidegrees,
so exactly the single-factor lines are recovered for $3d$
factors as well. Thus the induced birational map of $S^{3d}$
is a regular product map up to permutation of all positions.
It commutes with the product blowdowns.

The locus over which the product blowdown has positive
dimensional fibre has $2d$ irreducible components. For each
block these are the inverse images of the two centres under
projection to the block, of codimensions six and four. Indeed
the fibre is the product of the individual fibres, so the
locus is their union. Each listed component has general points
in no other component, by independently choosing the remaining
factors off their centres. This remains true although components
belonging to different blocks intersect.

For any such component, the set of surface positions to which
it fails to project surjectively is precisely its block. The
point component projects there to points and the surface
component to $D$ in each position. This intrinsic description
under product maps forces the permutation to carry whole
blocks to whole blocks. The two components with the same
block are distinguished by dimension. Thus in each block
the recovered product map matches both centres and lifts to
the corresponding blowup. These lifts, with the permutation,
agree on a dense open with the given isomorphism and hence
coincide with it.
\end{proof}

In particular the full geometric automorphism group of
$W_1^d$ is $G^d\rtimes\mathfrak S_d$, with every element
defined over $\Q$ in these untwisted identifications.
The same recovery applies over any characteristic-zero
field after base change. In comparing two products specified
over that field the recovered permutation is constant and
each corresponding component must itself respect descent.

\section{A classification by partitions}
Let $U_1,\dots,U_d$ be two-dimensional subspaces as above,
allowing repetitions. Put
\[
 X=\prod_{i=1}^d X(0,U_i),\qquad
 \mathcal M=\coprod_{i=1}^d U_i^\circ
\]
where $\coprod$ keeps multiplicities. A partition of
$\mathcal M$ here means a multiset of two-dimensional
subspaces $V_1,\dots,V_d$ whose multisets of nonzero members
jointly reproduce $\mathcal M$. Give each $V_i$ an integer
$n_i$, retaining the multiset of pairs $(V_i,n_i)$. In
particular repeated occurrences of the same subspace are
unlabelled except for their assigned integers.

\begin{theorem}\label{partitions}
All almost-everywhere companions of $X$ are represented,
without repetitions at the level of multisets of pairs, by
\[
 \prod_{i=1}^d X(n_i,V_i)
\]
as the partition and integers vary. Suppose moreover that
the compositum of the splitting fields of all characters in
$\mathcal M$ has cyclic decomposition groups at every place
of $k$. Then the same list is exactly $\cS_k(X)$.
\end{theorem}
\begin{proof}
Over $\bar k$ each candidate is identified with $W_1^d$ by
the same spreading argument as before. Its descent datum
is a homomorphism
\[
 \rho:\Gamma_k\to G^d\rtimes\mathfrak S_d
\]
of finite image, whereas that of $X$ is the product of the
$J_{\xi_i}$ with no block permutations. At each individual
$\gamma\in\Gamma_k$ the two values are conjugate by the
Chebotarev argument, even with a finite exceptional set of
places. Projecting to permutations shows that $\rho$ has
trivial permutation. Write $\rho_i$ for its component in
block $i$.

Inside a single $G$, all the pairs of entries equal to $j$
with the other entry the identity are conjugate via permutations
of the three positions. For each $\gamma$, the value
$\rho_i(\gamma)$ is therefore either the identity or conjugate
to such a pair. In particular its internal permutation is
trivial, so $\rho_i$ takes values in $A^3$. Each of its three
coordinate projections is a homomorphism all of whose nontrivial
values are conjugate to $j$. Such an image has order at most
two. Indeed a group of exponent two is abelian, and a conjugate
of $j$ has centralizer of order two. Thus there are three
characters $\psi_{il}$, $1\le l\le3$, and fixed individual
conjugators in $A$ converting these homomorphisms to powers
of $j$. For each argument exactly zero or two characters
in the block are active. Consequently $\sum_l\psi_{il}=0$.

For every $\gamma$ the number of active entries across all
blocks agrees for $\rho$ and the reference, since conjugation
can permute the blocks and positions but preserves nonidentity
of each entry. In particular
\[
 \sum_{i,l}(-1)^{\psi_{il}(\gamma)}
       =\sum_{\alpha\in\mathcal M}(-1)^{\alpha(\gamma)} .
\]
On a finite common elementary abelian quotient of $\Gamma_k$,
orthogonality of characters gives equality of these multisets.
None is zero since the reference has no zero character. Thus
in each block the three $\psi_{il}$ are the three nonzero
members of a two-dimensional subspace $V_i$. This gives the
required partition. In particular no extra character outside
the original multiset is introduced, even though no common
splitting field for the unknown companion was assumed.

The individual conjugators in each block have a product
multiplier in $\Lambda$. Using Proposition~\ref{isos} to
transport the descent datum changes the corresponding centre
parameter by precisely that multiplier. Correct the sign
using $j$ and obtain $X(n_i,V_i)$ for some integer $n_i$.
This proves necessity. By Lemma~\ref{blocks} and
Proposition~\ref{fieldtest}, global equivalence of two such
products means equality of the multisets of pairs.

Conversely suppose a partition and integers are given. At
a place with cyclic decomposition group in the indicated
compositum the image is trivial or of order two. If trivial,
every block splits and all parameters are equivalent. Otherwise
let $\gamma$ lift a generator of the local image. In each block
the restricted triple has either no active entries or exactly
two copies of the same nonzero local character and one trivial
entry. The nonzero character is independent of which active
block is used, since the whole image is cyclic of order two.
The number of active blocks is
\[
 \frac12\,\#\{\alpha\in\mathcal M:\alpha(\gamma)=1\},
\]
counted with multiplicity. This is independent of the
partition. Match the active blocks on the two sides and then
the inactive blocks. In each pair a trivial coordinate permits
all exponent corrections by Proposition~\ref{fieldtest}.
This proves local isomorphism at all such places, which include
all but finitely many. It proves full local isomorphism under
the stated extra hypothesis.
\end{proof}

At any remaining place there is an exact additional test.
Restrict each triple to a decomposition group. Form the
multiset of restricted triples up to order within a block,
keeping the integer attached to a block only when its
restricted rank is two. Compare with the analogous multiset
for the reference, with every reference integer zero.
Equality is necessary by Lemma~\ref{blocks} and sufficient
by Proposition~\ref{fieldtest}. This finishes the classification
for arbitrary composita by finitely many further local checks.

\section{A product whose companions mix its factors}
To realize many independent characters with cyclic local
image over $\Q$, choose primes $p_1,\ldots,p_t$ recursively,
each congruent to one modulo eight and each new prime
congruent to one modulo all previous primes. Dirichlet's
theorem permits each choice. At a ramifying prime the
other primes are squares by the congruences and quadratic
reciprocity. At two they are all squares. At every remaining
odd prime they are units and hence generate a local image of
rank at most one. At infinity they are positive. The global
characters are independent by their valuations at the chosen
primes. This also works over any number field by choosing
the primes unramified in a normal closure of the field. Every
nontrivial product of the square roots then gives a quadratic
field ramified at one of the chosen primes, proving the needed
disjointness.

Choose four independent characters $a,b,c,d$ of this kind.
Consider the array
\[
 \begin{pmatrix}
 a & b & a+b\\
 c & d & c+d\\
 a+c & b+d & a+b+c+d
 \end{pmatrix}.
\]
Every row and every column consists of three distinct nonzero
characters with sum zero. Let $U_1,U_2,U_3$ be the row
subspaces and $V_1,V_2,V_3$ the column subspaces. All nine
entries are distinct by independence, so no row subspace
equals any column subspace.

\begin{corollary}
For this choice,
\[
 X_{\rm row}=\prod_{i=1}^3 X(0,U_i),\qquad
 X_{\rm col}=\prod_{i=1}^3 X(0,V_i)
\]
are companions of dimension 18. No product obtained by taking
one companion of each row factor is isomorphic to the column
product. Every choice of three integer indices on the column
product gives a further companion, with distinct triples
yielding distinct global classes.
\end{corollary}
\begin{proof}
The multisets of characters agree and the joint extension is
locally cyclic, so Theorem~\ref{partitions} applies. By
Theorem~\ref{weak} every companion of a row factor retains
its character subspace. The two sets of subspaces are disjoint,
and the columns are all distinct.
\end{proof}

This example is minimal with respect to the number of blocks
for a change of partition by this rule. For two equal
subspaces there are only three possible distinct nonzero
members, so the partition is forced. For two distinct
subspaces with intersection zero, a triple using a member
from each has sum of those two members in neither subspace.
For two distinct subspaces meeting in a line, a pair with
one member exclusive to each has sum in neither, by the same
argument. A valid triple must then lie within one of the
original two subspaces, which forces the partition including
multiplicities. Thus one or two blocks cannot exhibit the
displayed change.

\section{Several independent integer parameters}
There are useful examples at the opposite extreme in which
the partition is forced for any number of blocks. Choose
$2d$ independent characters with cyclic local image and
pair the basis elements into $d$ two-dimensional subspaces.
These subspaces are in direct sum. The sum of nonzero members
from two different summands belongs to none of the summands,
so every valid triple lies in a single subspace. Since the
subspaces are distinct, the classification of
Theorem~\ref{partitions} gives a bijection
\[
 \Z^d\ \xrightarrow{\ \sim\ }\ \cS_k(X),
 \qquad (n_1,\ldots,n_d)\longmapsto
  \left[\prod_{i=1}^d X(n_i,U_i)\right]_k.
\]
Here the integer coordinates have a field-theoretic meaning.
Adjoining one square root from $U_i$ eliminates precisely
the $i$-th coordinate of this comparison. Indeed restriction
of the full character space to the quadratic extension has
kernel the line spanned by that character. The other subspaces
remain independent of rank two and the affected block becomes
rank one. Lemma~\ref{blocks} forbids exchanging those other
distinct subspaces or exchanging one with the rank-one
triple. The same construction eliminates any prescribed
subset of coordinates by adjoining one such square root for
each of its indices.

By contrast if $U_1=\cdots=U_d$, the partition is again
forced but the independent order of the labels is lost.
Then the companion set is parametrized by multisets of
$d$ integers. These two cases distinguish the number of
independent parameters from the number of distinguishable
positions in the product.

\chapter{Three characters and a subgroup membership test}
\label{sec:subgroup}

For the sixfold of Theorem~\ref{exact} the integer parameter is
detected by finite quotients of a discrete automorphism group.
It is useful to know how much of this conclusion is forced
by the three-character argument itself. We give an independent
group construction answering this question. It is inspired
by the comparison problems in \cite{MP,MPsix}. It avoids any
geometric realization hypothesis. The group we construct has
an elementary torsion obstruction to acting faithfully on the
sixfolds, which we explain at the end of the chapter.

\section{Simultaneous conjugacy for a given subgroup}
Let $D_0$ be a finitely generated group and $J_0\le D_0$ a
finitely generated subgroup. Here $D_0$ denotes an abstract
group, unrelated to the curve $D$. Define its profinite closure
test by
\[
 \overline{J_0}=\{g\in D_0:\pi(g)\in\pi(J_0)
                   \text{ for every finite quotient }\pi\text{ of }D_0\}.
\]
This is the closure taken inside the discrete underlying set
equipped with the profinite topology. Denote by $V$ the
even plane in $\F_2^3$ as in Chapter~\ref{sec:profinite}.

\begin{theorem}\label{transfer}
There is a finitely generated group $P_0$ and a computable
word assignment $g\mapsto \beta_g:V\to P_0$ from words on
a chosen generating set of $D_0$ to homomorphisms, such that
\begin{align*}
 \beta_g\sim_{P_0}\beta_h
       &\ \Longleftrightarrow\ h^{-1}g\in J_0,\\
 \beta_g\sim_{\widehat P_0}\beta_h
       &\ \Longleftrightarrow\ h^{-1}g\in\overline{J_0}.
\end{align*}
All pairs of restrictions to the same cyclic subgroup of $V$
are conjugate in $P_0$. If $D_0$ is residually finite then so
is $P_0$. If the word problem in $D_0$ is decidable then the
word problem in $P_0$ is decidable.
\end{theorem}

\begin{proof}
Use the acting group
\[
 T=D_0\times D_0\times J_0,\qquad t=(x,y,z).
\]
Let $\Omega$ be the disjoint union of three copies of the set
$D_0$. On their respective coordinates $s$ define the actions
\begin{equation}\label{acts}
 s\longmapsto x s y^{-1},\qquad
 s\longmapsto y s z^{-1},\qquad
 s\longmapsto xs .
\end{equation}
These are left actions with each orbit a whole copy. Let
$M_0=\F_2^{(\Omega)}$ be the additive group of functions with
finite support and write $e_{i,s}$ for its basis vector at
position $s$ in copy $i$. Take the permutation semidirect
product $P_0=M_0\rtimes T$. The generators of $T$ and the
three vectors $e_{i,1}$ generate $P_0$ by transitivity.
A word can be evaluated by carrying along its current $T$
component and adding translates of the three basis vectors,
cancelling identical positions in pairs. This uses only word
equality in $D_0$, with the $J_0$ coordinate written using
its specified generators in $D_0$.

For $v=(v_1,v_2,v_3)\in V$ put
\[
 \beta_g(v)=v_1 e_{1,1}+v_2 e_{2,1}+v_3 e_{3,g^{-1}} .
\]
The image lies in the elementary abelian subgroup $M_0$,
so this is a homomorphism. The third vector is obtained by
conjugating $e_{3,1}$ by $(g^{-1},1,1)$, giving the stated
computable word assignment. Conjugation on $M_0$ uses only
the $T$ component. Thus to send $\beta_g$ to $\beta_h$ on
the whole of $V$ the necessary and sufficient conditions
are
\begin{equation}\label{constraints}
 x=y,\qquad y=z,\qquad x=h^{-1}g .
\end{equation}
Indeed the three supports occupy disjoint copies, and each
coordinate occurs in a value of the homomorphism. The last
coordinate $z$ belongs to $J_0$, so these conditions are
simultaneously soluble exactly when $h^{-1}g\in J_0$.
Each nonzero element of $V$ activates just two of them.
The first two hold at the identity. The first and third hold
with $x=y=h^{-1}g$, $z=1$. The second and third hold with
$y=z=1$, $x=h^{-1}g$. This proves all ordinary conjugacy
statements.

Suppose first that $h^{-1}g\in\overline{J_0}$. In a given
finite quotient $\theta$ of $P_0$, restrict to the first
factor of $T$. Choose $a\in J_0$ with the same image as
$h^{-1}g$ in that finite image of $D_0$. Conjugation by
$(a,a,a)$ fixes the first two basis positions and translates
the last to $a g^{-1}$. In the quotient its basis vector
equals the one at $h^{-1}$ since both are conjugates of
$e_{3,1}$ by equal images in the first factor. This is
simultaneous conjugacy in the given finite quotient. Taking
joint finite images and using compactness gives conjugacy
in the profinite completion.

Conversely let $\pi:D_0\to B$ be a finite quotient with
$\pi(h^{-1}g)\notin\pi(J_0)$. Use the identical construction
over $B$ with subgroup $\pi(J_0)$, sending $e_{i,s}$ to
$e_{i,\pi(s)}$. This assignment is equivariant by
\eqref{acts}, hence defines a finite quotient of $P_0$.
There \eqref{constraints} have no simultaneous solution.
Thus conjugacy in the profinite completion is impossible.

These latter finite quotients also prove residual finiteness
if $D_0$ is residually finite. A nontrivial component in
$T$ survives some finite image of $D_0$. A nonzero element
of $M_0$ has finite support, so choose a joint finite image
of $D_0$ separating all its distinct positions within each
copy. Its image is still nonzero.
\end{proof}

\section{The corresponding local problem}
For any finitely generated discrete group $P_0$ viewed as a
constant Galois group of coefficients, its continuous
nonabelian first cohomology consists of conjugacy classes of
continuous homomorphisms $\Gamma_k\to P_0$. Fix a surjection
$\chi:\Gamma_k\to V$ with cyclic image on each decomposition
group, for instance the triple of $13,17,221$ over $\Q$.
The composites $\beta_g\chi$ are continuous since they factor
through the four-group. They all have the same local conjugacy
classes and the same comparison tests as in
Theorem~\ref{transfer} over the full group, by surjectivity.
Thus a single fibre of the restriction map
\[
 H^1(\Gamma_k,P_0)\longrightarrow
       \prod_v H^1(\Gamma_v,P_0)
\]
contains the entire coset comparison problem of $J_0$.
In this statement the coefficients carry the trivial Galois
action. The distinguished fibre is over the local classes of
$\beta_1\chi$, which need not be trivial classes.

This last distinction is essential. For constant discrete
coefficients the fibre over the family of trivial local classes
is always trivial. Indeed a continuous homomorphism has finite
image by compactness and is trivial on every decomposition
group if it represents a locally trivial class. Chebotarev
forces the entire finite image to be trivial. The companion
problem on a twisted reference is a fibre away from that
distinguished point when expressed in the untwisted coefficient
group. Equivalently, by changing the Galois action through
conjugation by the reference homomorphism one can move that
fibre to a kernel of a new restriction map.

\section{A computability consequence for abstract coefficients}
Let $Q_0=F_0/R_0$ be any finitely presented group, with $F_0$
a finite-rank free group and $R_0$ the normal closure of a
finite list of relators. Use the classical Mihailova subgroup
\cite{BV}
\[
 D_0=F_0\times F_0,\quad
 J_0=\{(u,v):uR_0=vR_0\}.
\]
It is generated by the diagonal generators and the pairs
$(r,1)$ for the chosen relators. For if $uR_0=vR_0$, write
$(u,v)=(uv^{-1},1)(v,v)$ and express the first component
using conjugation of relators by diagonal words.

With inputs $g=(u,1), h=(v,1)$ in Theorem~\ref{transfer},
ordinary simultaneous conjugacy is exactly word equality
in $Q_0$. Profinite simultaneous conjugacy is exactly equality
in $\widehat Q_0$. To see the latter, a separating finite
quotient of $Q_0$ gives a product quotient of $D_0$ separating
$(v^{-1}u,1)$ from the diagonal. Conversely suppose $v^{-1}u$
maps trivially in every finite quotient of $Q_0$. In any
finite image of $D_0$ restrict to the first free factor and
quotient its finite image by the image of $R_0$. This is a
finite quotient of $Q_0$, so the image of $v^{-1}u$ in the
first factor was already in the image of $R_0$. Thus the
pair belongs to the image of $J_0$ in that finite quotient.

A computably enumerable equivalence relation on word inputs
is called universal if every computably enumerable equivalence
relation can be reduced to it by a computable map preserving
both equality and inequality of classes. Take $Q_0$ with
universal word equality, whose existence is recalled and
strengthened in \cite{NS}. Then one fixed finitely generated
residually finite $P_0$ with decidable word problem has a
universal simultaneous conjugacy relation on the indicated
sequence of maps $V\to P_0$. Indeed the word problem for
$F_0\times F_0$ is decidable and this group is residually
finite. The conjugacy test is computably enumerable by
listing candidate conjugators and evaluating words. The
universality lower bound follows from the equality test in
$Q_0$ just proved. The local restrictions of these inputs
remain mutually conjugate.

\section{A limitation on geometric realization}
For infinite $D_0$ the additive subgroup $M_0$ is an
infinite elementary abelian group of exponent two. It cannot
be embedded in the sixfold automorphism group $G$ of
Chapter~\ref{sec:group}. Indeed $B$ is torsion-free and has
finite index in $G$, so every elementary abelian subgroup
injects into the finite quotient $G/B$.

There is a more general obstruction. Suppose $W$ is a smooth
complex projective variety with $\Pic^0(W)=0$ and no vector
fields. Then $\Aut(W)$ contains no infinite elementary abelian
subgroup of exponent two. To prove this, its action on
$\NS(W)\otimes\Q$ sends any such subgroup into a finite
group. The commuting involutions are simultaneously
diagonalizable with eigenvalues in $\sign$. One can
successively split into common eigenspaces, with each
proper splitting increasing the number of summands up to
the fixed dimension. The kernel of this rational action
preserves an integral ample class up to torsion. A fixed
multiple kills the torsion since $\NS(W)$ is finitely
generated, and the vanishing of $\Pic^0(W)$ makes this
a fixed ample bundle. Its automorphism group is finite
by the polarized stabilizer argument of Lemma~\ref{plane}.
Both the image and kernel on the proposed subgroup are
therefore finite.

Consequently the explicit abstract construction does not
give universal rational isomorphism on our sixfolds. For
that geometric problem the group realized as a stabilizer
must meet additional constraints, precisely the issue
addressed by the different groups in the MathProofs drafts
\cite{MP,MPsix}. Here the integer test, its finite quotients,
and the more complicated partition test for products have
all been derived directly from the recovered geometric
automorphism groups.

\chapter{Abelian factors and the Grothendieck ring}
\label{sec:abelian}

The equal class in \eqref{groth} is compatible with many
nonisomorphic varieties. In this chapter we show how the
companion sets behave after multiplication by an abelian
variety, and how this interacts with examples of noncancellation
in the Grothendieck ring. The last application isolates its
external hypothesis explicitly.

\section{Recovering both factors}
Use any of the sixfolds $X$ of the earlier chapters over a
number field $k$. More generally we can use their finite
products. They have $k$-points, no geometric one-forms, and
no geometric vector fields. For the first vanishing extend
one-forms over the blowdown centres, then use the product
of K3 surfaces. For the second argue as in
Chapter~\ref{sec:local}. Both statements pass to products.
Let $A_0$ be an abelian variety over $k$ of positive dimension.
We consider $A_0$ as a projective variety, allowing translations
in its automorphism group.

\begin{lemma}\label{abelsplit}
For any two such products $X\times A_0$ and $X'\times A_1$,
every geometric isomorphism is a product of an isomorphism
$X\to X'$ and an isomorphism $A_0\to A_1$. Over $k$ the same
is true of $k$-isomorphisms.
\end{lemma}
\begin{proof}
Any morphism from $X$ to an abelian variety is constant
geometrically. Indeed translation-invariant one-forms span the
cotangent space of the abelian variety at each point, whereas
their pullbacks vanish. In characteristic zero a map with
zero differential from a smooth integral variety is constant,
by the separability argument of Lemma~\ref{product} applied
to its image. Thus the projection of a geometric isomorphism
onto $A_1$ factors through $A_0$, as is seen by restricting to
one slice through a point of $X$ and comparing on all geometric
points. The inverse gives an inverse on the abelian factors.
This identifies the fibres with copies of $X$ and $X'$.

It remains to see that the isomorphisms between the fibres
are constant. They form a morphism from the connected variety
$A_0$ into the scheme of isomorphisms from $X$ to $X'$, via
the family of graphs. This scheme is locally of finite type,
and whenever nonempty is geometrically a translate of the
automorphism scheme of $X$. Vanishing of vector fields makes
its geometric points isolated. Hence the family is constant.
Both factors are uniquely determined by the original map, so
a $k$-isomorphism has both components defined over $k$.
\end{proof}

\begin{theorem}\label{abets}
The product construction gives a bijection
\[
 \cS_k(X)\times\cS_k(A_0)
     \ \longrightarrow\ \cS_k(X\times A_0).
\]
Here a companion of $A_0$ is allowed to have no specified
rational point.
\end{theorem}
\begin{proof}
Over an algebraic closure the full automorphism group is the
direct product by Lemma~\ref{abelsplit}. This identification
is compatible with Galois conjugation, with the original
product defined over $k$. A descent cocycle for an arbitrary
companion therefore splits into two cocycles. Both descend
to projective varieties by finite Galois descent, using a
finite extension defining the original identification and
the component maps. Their product realizes the given form.
Local isomorphisms between the original product and this
form, after geometric identification of its factors, are
again product maps by the same lemma. Thus they give local
isomorphisms on both factors. Conversely products of local
comparisons always work. Equality of two descended forms
is tested by the two component cocycle equivalences, since
the conjugating geometric automorphism also splits.
\end{proof}

For instance taking $X=X_1^\star$ over $\Q$ gives the
description $\Z\times\cS_\Q(A_0)$. This neither determines
the abelian companion set nor presupposes its finiteness.
The countably infinite subset obtained by holding its second
coordinate fixed is already explicit. No abelian factor can
erase a distinction between two integer indices in this way.

\section{Square-zero differences}
Let $A_0,A_1$ be abelian varieties over $k$ satisfying
\begin{equation}\label{noncancel}
 A_0\not\simeq_k A_1,\qquad
 A_0^2\simeq_k A_0\times A_1\simeq_k A_1^2 .
\end{equation}
Isomorphism as varieties here is equivalent to isomorphism
as abelian varieties, since composing with a translation
makes an isomorphism preserve the origin and then the
rigidity theorem makes it a homomorphism. Put
$Y_{n,i}=X_{2^n}^\star\times A_i$, taking the square classes
for $X^\star$ so that Theorem~\ref{exact} applies over $k$.
For each fixed $i$ these are pairwise nonisomorphic companions
as $n$ varies. Lemma~\ref{abelsplit} separates the two rows
as global varieties, and separates them locally at any place
where $A_0$ and $A_1$ are not isomorphic.

\begin{proposition}\label{nil}
Assuming \eqref{noncancel}, the element
\[
 y=[Y_{n,1}]-[Y_{m,0}]
   \ \in\ K_0(\operatorname{Var}_k)
\]
is independent of $n,m$ and satisfies
$y^2=0$, $y\notin(\mathbb L)$. For arbitrary integers $n,m$,
\[
 Y_{n,0}\times Y_{m,0}
 \ \simeq_k\ Y_{n,0}\times Y_{m,1}
 \ \simeq_k\ Y_{n,1}\times Y_{m,1}.
\]
If a product of two such varieties is isomorphic to another
such product, their multisets of two integer indices coincide.
\end{proposition}
\begin{proof}
Independence follows from \eqref{groth}. Write their common
sixfold class as $x$. We have $y=x([A_1]-[A_0])$, and the
second factor squares to zero by \eqref{noncancel}. The
product isomorphisms follow directly by regrouping factors.
Conversely Lemma~\ref{abelsplit} recovers the product of
the two sixfolds, and Lemma~\ref{blocks} then recovers the
multiset of integer indices by Theorem~\ref{exact}.

For nonvanishing modulo $\mathbb L$, we give a short additive
test. By Bittner's presentation \cite{Bittner} in characteristic
zero, it suffices to specify a value on each smooth connected
projective variety, extending by additivity over components
and respecting the blowup relations. Use the free abelian
group on $k$-isomorphism classes of abelian varieties and send
a smooth connected projective variety $V_0$ to the generator
corresponding to $\Pic^0_{V_0/k}$. If it is not geometrically
connected the identity component is still an abelian variety,
as can be checked over $\bar k$ on the geometric components.
The assignment respects the relations. Blowing up a smooth
centre of codimension at least two adds free exceptional
divisor classes geometrically and preserves the Picard variety
by pullback. The exceptional projective bundles have the same
Picard varieties as their bases, also by pullback. Codimension
one gives the identity blowup. These assertions follow equally
by the geometric Picard formulas and descent of the canonical
pullback maps. The same projective bundle argument shows that
multiplication by $\mathbb L=[\PP^1]-1$ gives zero under this
additive test on every generator, and hence on every class.

For our products $\Pic^0$ is the dual abelian variety $A_i^\vee$,
since the sixfold has trivial Picard variety. For example
pullback from $A_i$ has a left inverse from a rational slice,
and the two dimensions agree by the formula for $H^1(\mathcal O)$
of a product. The two duals are not isomorphic by biduality and
\eqref{noncancel}. Thus the additive test sends $y$ to the
difference of two distinct generators and proves the assertion.
\end{proof}

The preceding proposition is an implication with elementary
inputs once a pair \eqref{noncancel} is given. An external
source for such a pair over $\Q$ is the explicit fourfold
construction in the AI-generated Hexagon manuscript
\cite[Theorems 3.1 and 4.1]{Ganz}. Using that result gives
two rows of ten-dimensional varieties as above. That extra
existence input is separate from our proofs about sixfolds,
and we have not independently verified its quaternionic
endomorphism calculation. In particular no nonzero
nilpotent is claimed from the difference of two sixfold
companions themselves. Their classes are already equal.

There is a separate conclusion requiring no noncancellation
example. For \emph{any} abelian variety $A_0$ the classes
of $X_{2^n}^\star\times A_0$ coincide in the Grothendieck
ring by \eqref{groth}. Nevertheless every finite product
of these varieties determines the multiset of its indices.
Indeed the dimension first gives the number of factors,
Lemma~\ref{abelsplit} recovers the sixfold product, and
Lemma~\ref{blocks} recovers its individual factors up to
permutation. Thus even the product comparison distinguishes
these indices after adjoining the abelian factors.

\appendix
\chapter{Reproducing the finite calculation}
\label{sec:code}

This appendix gives the complete short verifier for
Lemma~\ref{rank}. Its three parts can be run independently.
The field arithmetic uses an integer representation of
polynomials, with table-based addition in low and high base-three
digits. The Gr\"obner basis and the finite-field stages can be
replaced by independent implementations without sharing any
intermediate files. The last stage takes only the nine integer
traces.

\section{What the computation certifies}
The geometric check requires emptiness of certain schemes
over the algebraic closure. Checking only rational points of
the residue field would miss conjugate pairs of whole lines or
singularities at closed points of higher degree. The unit ideal
checks in the first routine address this issue. For the
original affine chart the ideal of the singular scheme equals
the maximal ideal of the origin. This gives the precise
singular scheme on that chart over the residue field. The ordinary double
point calculation and the smooth relative blowup are separate
geometric steps in the proof.

In the second routine write $d$ for the field degree, $Q=3^d$
and $m=m_d$. The quotient $\F_3[T]/(T^d-m(T))$ has exactly
$Q$ elements by division by a monic polynomial. The loop
constructing the powers of $T$ checks that the nonzero
elements form a cyclic group of order $Q-1$. Hence there
are no zero divisors and the character of a power is determined
by parity of the exponent. When reducing $T$ times the current
element the coefficient of $T^d$ is its top digit, and
\texttt{reduction} contains $0,m,2m$ in that order. Entry
indices in \texttt{tab} encode elements of the low or high
part of a base-three representation. Digitwise addition in
characteristic three has no carry. The function \texttt{mul}
uses logarithms only after the cycle test, with zero products
handled explicitly. The bounds $Q\le19683$ and
$|s_d|\le(Q+1)^2$ keep all stored field indices well within
signed 32 bits, and summation uses signed 64 bits and Python
integers.

The array $X$ in the routine is the list of degree-one
monomials of the first coordinate on the affine chart, with
an additional entry to represent infinity. More precisely the
three arrays $X0,X,X2$ store $v^2,uv,u^2$ for $x=(u:v)$.
At infinity they give $(0,0,1)$. The list indexed by $z$
is processed one Frobenius orbit at a time, with infinity
its own orbit. If all three binary coefficients vanished
simultaneously at some pair, the discriminant character
formula would miss $Q$ extra roots at that pair. An assertion
checks this again along the computation.

The last routine performs the Newton calculation over exact
rational numbers. It tests irreducibility by iteration of
Frobenius on a polynomial ring over $\F_{13}$. The modular
remainder routine allows a nonmonic divisor, since the
polynomial in the lemma has leading coefficient three.
The three degrees at the end of a correct run are $0,0,18$.
The script prints the intermediate residues of degrees
at most 17, in increasing order of exponent. Trailing zeros
are omitted.

\section{Complete verifier}
Save the listing as \texttt{verify.py} or use the accompanying
file. Run \texttt{python verify.py} with Python 3, NumPy and
SymPy in an environment with assertions enabled. No database,
random sampling or web access is involved.
{\fontsize{9.5pt}{11.6pt}\selectfont
\begin{verbatim}
"""Verification of the rank-four model.

Use Python 3 with NumPy and SymPy. No external input.
The character sum uses the projection forgetting y.
"""
from itertools import product
from fractions import Fraction
import numpy as np
import sympy as sp


def check_geometry():
    x, y, z = xyz = sp.symbols("x y z")
    f = (x**2 + (y+2*z)*(y+z) + x**2*y + x**2*z**2
         + x**2*y*z**2 + x**2*y**2*z + x**2*y**2*z**2
         - x*y*z*(1+y)*(1+z) + y**2*z**2)
    for bits in product(range(2), repeat=3):
        h = f.expand()
        for bit, t in zip(bits, xyz):
            if bit:
                h = (t**2 * h.subs(t, 1/t)).expand()
        G = sp.groebner([h]+[h.diff(t) for t in xyz], *xyz,
                        order="grevlex", modulus=3)
        expected = [1] if any(bits) else list(xyz)
        assert list(G) == expected, (bits, G)
    for t in xyz:
        base = [u for u in xyz if t != u]
        for bits in product(range(2), repeat=2):
            h = f.expand()
            for bit, u in zip(bits, base):
                if bit:
                    h = (u**2 * h.subs(u, 1/u)).expand()
            coefs = [h.coeff(t, i) for i in range(3)]
            G = sp.groebner(coefs, *base,
                            order="grevlex", modulus=3)
            assert list(G) == [1], (t, bits, G)
    print("Jacobian and whole-line checks passed.")


def trace(d, m):
    # An integer names a polynomial of degree < d in base 3,
    # with constant coefficient the least significant digit.
    q = 3**d
    idx = np.arange(q, dtype=np.int32)
    h = 3**((d+1)//2)
    r = idx[:h]
    tab = np.zeros((h, h), dtype=np.int32)
    for i in range((d+1)//2):
        digit = (r // (3**i)) % 3
        tab += 3**i * ((digit[:, None]+digit[None, :]) % 3)

    def add(a, b):
        return tab[a % h, b % h] + h * tab[a // h, b // h]

    # Test a full cycle of units in the quotient.
    powers = np.empty(q-1, dtype=np.int32)
    reduction = [0, m, int(add(m, m))]
    x = 1
    for i in range(q-1):
        powers[i] = x
        x = int(add((x*3) % q, reduction[(x*3)//q]))
    assert x == 1 and np.array_equal(np.sort(powers), idx[1:])
    log = np.zeros(q, dtype=np.int32)
    log[powers] = np.arange(q-1, dtype=np.int32)
    char = 1-2*(log % 2)
    char[0] = 0
    neg = add(idx, idx)

    def mul(a, b):
        return np.where((a == 0) | (b == 0), 0,
                        powers[(log[a]+log[b]) % (q-1)])

    # Homogeneous powers of x for x in P^1, infinity last.
    X = np.append(idx, np.int32(0))
    X2 = mul(X, X)
    X2[-1] = 1
    X0 = np.ones_like(X)
    X0[-1] = 0
    seen = np.zeros(q+1, dtype=bool)
    total = 0
    for z in range(q+1):
        if seen[z]:
            continue
        length = 0
        u = z
        while not seen[u]:
            seen[u] = True
            length += 1
            if u != q:
                u = int(mul(mul(u, u), u))
        assert u == z
        Z = (0, 0, 1) if z == q else (1, z, int(mul(z, z)))
        z0, z1, z2 = Z
        a, b = add(z0, z2), add(z1, z2)
        # Coefficients A y^2 + B y + C of the reduced equation.
        A = add(mul(add(X2, neg[X]), b), mul(X0, a))
        B = add(mul(X2, a), neg[mul(X, b)])
        C = add(mul(X2, a), neg[mul(X0, z2)])
        assert not np.any((A == 0) & (B == 0) & (C == 0))
        delta = add(mul(B, B), neg[mul(A, C)])
        row = int(np.sum(char[delta], dtype=np.int64))
        total += length * row
    assert seen.all()
    return total-q


def characteristic(traces):
    c = [Fraction(1)]
    for n in range(1, 10):
        c.append(-sum(c[n-i] * traces[i-1] / 3**i
                      for i in range(1, n+1))/n)
    a = [3*t for t in c]
    assert a == [3, 1, 2, 2, 2, -1, 2, 1, 3, 2]
    coeff = [int(t) for t in a+a[-2::-1]]
    # Ascending coefficients. Successive 13-th powers modulo P.
    def trim(v):
        while v and not v[-1]:
            v.pop()
        return v

    def rem(v, w):
        v = trim(v[:])
        while len(v) >= len(w):
            t = v[-1]*pow(w[-1], -1, 13)
            shift = len(v)-len(w)
            for i, b in enumerate(w):
                v[shift+i] = (v[shift+i]-t*b) % 13
            trim(v)
        return v

    def gcd_degree(v, w):
        while w:
            v, w = w, rem(v, w)
        return len(v)-1

    v = [0, 1]
    for n in range(1, 19):
        u = [0] * (13*len(v))
        u[::13] = v
        v = rem(u, coeff)
        if n in (6, 9, 18):
            w = v[:] + [0, 0]
            w[1] = (w[1]-1) % 13
            w = trim(w)
            degree = gcd_degree(coeff, w)
            print("n =", n, "residue", v, "gcd degree", degree)
            assert degree == (18 if n == 18 else 0)
    print("Irreducibility test passed.")


if __name__ == "__main__":
    if not __debug__:
        raise RuntimeError("Run with assertions enabled")
    check_geometry()
    traces = []
    for d, m in enumerate([2, 4, 5, 4, 5, 4, 11, 28, 41], 1):
        t = trace(d, m)
        traces.append(t)
        print(d, 3**d, m, t+3**d, t, flush=True)
    assert traces == [-1, -11, -37, -95, 974, -2141,
                      -5503, -43463, -30808]
    characteristic(traces)

\end{verbatim}
}

\section{A hand check at the first field}
The first row of the table can be verified without extension
arithmetic. In characteristic three the two-variable
coefficients in the $y$-projection are
\[
 (x^2-x)b+a,\qquad x^2 a-xb,\qquad x^2a-z^2
\]
for $a=1+z^2$, $b=z+z^2$, using finite $x,z$. Homogenize
for the last row and column. The following matrix records
the value of $\eta_3(B^2-AC)$, with $z$ indexing rows and
$x$ indexing columns in the order $0,1,-1,\infty$.
\[
 \begin{pmatrix}
 0 & 0 & 0 & 1\\
 -1 & 1 & 1 & 0\\
 -1 & -1 & -1 & 1\\
 1 & 0 & 1 & 0
 \end{pmatrix}
\]
Its entry sum is two. The singular model has $16+2=18$
points over $\F_3$, and resolving the node gives 21. After
subtracting the contributions $1+9+12$ from degrees zero
and four and the four visible divisor classes, the trace on
the complement is $-1$. In particular the normalization in
Newton's recursion gives $c_1=1/3$. This checks the sign of
the first coefficient and the exceptional-curve correction.


\begin{thebibliography}{99}
\phantomsection\addcontentsline{toc}{chapter}{Bibliography}
\small
\bibitem{Bittner} F.~Bittner,
\href{https://arxiv.org/abs/math/0111062}{The universal Euler
characteristic for varieties of characteristic zero},
\emph{Compositio Mathematica} 140 (2004), 1011--1032.
\bibitem{BV} O.~Bogopolski and E.~Ventura,
\href{https://arxiv.org/abs/0810.0690}{A recursive presentation
for Mihailova's subgroup}, arXiv:0810.0690.
\bibitem{CO} S.~Cantat and K.~Oguiso,
\href{https://arxiv.org/abs/1107.5862}{Birational automorphism
groups and the movable cone theorem for Calabi--Yau manifolds
of Wehler type via universal Coxeter groups}, arXiv:1107.5862.
\bibitem{DinhOg} T.-C.~Dinh and K.~Oguiso,
\href{https://arxiv.org/abs/1710.07019}{A surface with discrete
and non-finitely generated automorphism group}, arXiv:1710.07019.
\bibitem{Fulton} W.~Fulton,
\href{https://doi.org/10.1007/978-1-4612-1700-8}{Intersection
Theory}, second edition, Springer, 1998.
\bibitem{Ganz} D.~Ganz (contributor),
\href{https://hexagonmath.org/2612.01162v1}{The Grothendieck
ring of varieties is not reduced in characteristic zero},
Hexagon 2612.01162v1 (2026), research manuscript.
\bibitem{Huy} D.~Huybrechts,
\href{https://www.math.uni-bonn.de/people/huybrech/K3.html}{Lectures
on K3 Surfaces}, Cambridge University Press, 2016.
\bibitem{Les} J.~Lesieutre,
\href{https://arxiv.org/abs/1609.06391}{A projective variety with
discrete, non-finitely generated automorphism group},
arXiv:1609.06391.
\bibitem{LM} C.~Liedtke and Y.~Matsumoto,
\href{https://arxiv.org/abs/1411.4797}{Good reduction of K3
surfaces}, arXiv:1411.4797.
\bibitem{MP} MathProofs, D.~Ganz (contributor),
\href{https://github.com/Dugongue/MathProofs/tree/main/ManinGanzCompanions}{Companions,
finite generation and universal comparison}, research drafts (2026).
In particular the
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzCompanions/Companions.md}{projective
bundle construction},
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzCompanions/UniversalCompanions.md}{universal
comparison problem} and
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzCompanions/Transfer.md}{transfer
to finite images}.
\bibitem{MPsix} MathProofs, D.~Ganz (contributor),
\href{https://github.com/Dugongue/MathProofs/tree/main/ManinGanzSixfold}{A
six-dimensional companion family and its descent}, research drafts
(2026). The component manuscripts are
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzSixfold/Sixfold.md}{the
sixfold construction},
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzSixfold/GeoCheck.md}{the
explicit triquadric},
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzSixfold/NormalForm.md}{the
normal form},
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzSixfold/DescentCheck.md}{bundle
descent}, and
\href{https://github.com/Dugongue/MathProofs/blob/main/ManinGanzSixfold/UniversalCheck.md}{simultaneous
conjugacy}.
\bibitem{Mazur} B.~Mazur,
\href{https://arxiv.org/pdf/math/9307231\#page=10}{On the passage
from local to global in number theory},
\emph{Bulletin of the American Mathematical Society} 29 (1993),
14--50. See \S5, Conjecture~1, and the bounded-degree question
immediately following it.
\bibitem{NS} A.~Nies and A.~Sorbi,
\href{https://arxiv.org/abs/1609.03371}{Calibrating word problems
of groups via the complexity of equivalence relations},
arXiv:1609.03371.
\bibitem{Stallings} J.~Stallings,
\href{https://doi.org/10.2307/2373106}{A finitely presented group
whose 3-dimensional integral homology is not finitely generated},
\emph{American Journal of Mathematics} 85 (1963), 541--543.
\bibitem{Stacks} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0CCJ}{Descending
quasi-projective schemes}, Tag 0CCJ.
\bibitem{Takamatsu} T.~Takamatsu,
\href{https://arxiv.org/abs/2106.11651}{On the finiteness of
twists of irreducible symplectic varieties}, arXiv:2106.11651.
\bibitem{Totaro} B.~Totaro,
\href{https://library.slmath.org/books/Book59/files/68totaro.pdf}{Algebraic
surfaces and hyperbolic geometry}, in \emph{Current Developments
in Algebraic Geometry}, MSRI Publications 59 (2011).
\bibitem{vL} R.~van Luijk,
\href{https://arxiv.org/abs/math/0506416}{K3 surfaces with Picard
number one and infinitely many rational points}, arXiv:math/0506416.
\end{thebibliography}
\end{document}